\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage{tabularx,graphicx}
\usepackage[section]{placeins}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=1.12in]{geometry}
\hypersetup{
  pdftitle={Grothendieck rings of rank-eight fusion categories admitting a nontrivial faithful grading},
  pdfauthor={Kai Wang},
  pdfsubject={Classification of the Grothendieck rings of rank-eight fusion categories with a nontrivial faithful grading},
  pdfkeywords={fusion category, faithful grading, Grothendieck ring, Drinfeld center, formal codegree}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}
\numberwithin{equation}{section}

\newcommand{\C}{\mathcal C}
\newcommand{\B}{\mathcal B}
\newcommand{\M}{\mathcal M}
\newcommand{\Z}{\mathcal Z}
\newcommand{\Zc}{\mathcal Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Fib}{\mathrm{Fib}}

\DeclareMathOperator{\FPdim}{FPdim}
\newcommand{\FP}{\FPdim}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{Tr}
\renewcommand{\Vec}{\operatorname{Vec}}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\BrPic}{BrPic}
\DeclareMathOperator{\TY}{TY}
\DeclareMathOperator{\Inv}{Inv}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Out}{Out}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\tabnote}[1]{\par\vspace{5pt}\begin{minipage}{\linewidth}\footnotesize\raggedright #1\end{minipage}}
\title[Faithful gradings in rank eight]
  {Grothendieck rings of rank-8 fusion categories\\
   with nontrivial faithful grading}
\author{Kai Wang}
\dedicatory{%
  \begin{minipage}{0.92\textwidth}
  \centering\footnotesize\itshape
  \vspace{6pt}
  This work builds on and extends the ideas developed in the author's earlier\\
  joint work on fusion categories of ranks five, six, and seven~\cite{WD,WDL,WDL7}.\\[3pt]
  This manuscript was generated by AI and is currently undergoing human verification.%
  \vspace{5pt}
  \end{minipage}}
\date{}

\begin{document}
\begin{abstract}
We classify the Grothendieck rings of complex fusion categories of
rank eight admitting a nontrivial faithful grading.
Up to based-ring isomorphism, there are
fifty-four rings. Eighteen are integral, seven are strictly weakly
integral and twenty-nine have nonintegral total Frobenius--Perron
dimension. The proof combines induction to Drinfeld centers,
bounds on formal codegrees and finite computations. We give the
multiplication rules and a categorification of each ring.
\end{abstract}
\maketitle

\section{Introduction}
A group grading $\C=\bigoplus_{g\in G}\C_g$ is faithful if every
component is nonzero. We require $|G|>1$ and
$\C_g\otimes\C_h\subseteq\C_{gh}$. The group and the decomposition
are allowed to vary. Our equivalence relation is an isomorphism of
Grothendieck rings carrying the distinguished basis of simples onto
the distinguished basis. It need not preserve the chosen homogeneous
components. Equivalently, we study the categorifiable based rings of
rank eight with nontrivial universal grading group. This equivalence
follows since the supports of products of basis elements determine
which decompositions are gradings.

\begin{theorem}
\label{thm:all}
The Grothendieck rings of
complex fusion categories of rank eight admitting a nontrivial
faithful group grading are precisely the $54$ based rings of
Theorems~\ref{thm:main}, \ref{thm:int} and~\ref{main}.
They have the following distribution.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Case & Commutative & Noncommutative & Total\\
\midrule
Integral &13&5&18\\
Strictly weakly integral &5&2&7\\
Non-weakly integral &18&11&29\\
\midrule
Total &36&18&54\\
\bottomrule
\end{tabular}
\end{center}
Every ring on the list admits a faithful $C_2$-grading.
\end{theorem}

The choice of the grading matters even for the rank pattern.
For example, the rings $R_1$ and $R_3$ each have a grading of ranks
$(4,4)$ and another of ranks $(6,2)$. They account for both overlaps
in the last table of Appendix~\ref{app:catalog}.

We distinguish integrality of the individual Frobenius--Perron
dimensions from integrality of their sum of squares. If all simple
dimensions are integers, the universal grading need not be detected
by dimensions. For example a pointed category of rank eight may
have a nonabelian universal grading group. If their sum of squares
is integral and some simple dimension is not, the canonical
dimension grading of \cite{GN} already supplies a nontrivial faithful
grading. The last case has nonintegral total Frobenius--Perron
dimension. In this case the dimension field limits the number of
homogeneous components.

We start with the strictly weakly integral case because its
induction estimates apply also to the integral case. For two
components of ranks $(7,1)$ or $(6,2)$ the same bound of $315$
on the neutral dimension suffices in both cases. The integral
problem further requires distinguishing a ring of dimension $32$
that has a Hopf-algebra realization from an apparent candidate of
dimension $144$ with no suitable module category. For nonintegral
total dimension we compare ordinary and signed formal codegrees
using sphericalization. No braiding, pivotality or unitarity is
assumed. A common table check and the calculation of universal
gradings appear in Appendix~\ref{app:catalog}. The verification programs separate the finite searches from the
checks on the final multiplication tables. Appendix~\ref{app:catalog}
gives the commands to reproduce both calculations.

\section{Strictly weakly integral categories}\label{sec:swi}

The classification of Grothendieck rings of strictly weakly integral
fusion categories in ranks six and seven was studied in
\cite{WDL,WDL7}. In both ranks all the resulting rings are commutative.
In this branch at rank eight there are two ways in which commutativity can fail.
The group of invertible objects can be nonabelian, or a cyclic group
of invertible objects can act differently on the left and on the right
of the nonintegral simple objects. Both phenomena occur.

\begin{theorem}\label{thm:main}
Up to based-ring isomorphism, the Grothendieck rings of strictly
weakly integral fusion categories of rank $8$ are precisely the seven
rings in Table~\ref{tab:main}. The rings $R_3$ and $R_7$ are
noncommutative. The other five are commutative.
\end{theorem}

\begingroup
\setlength{\intextsep}{0pt}
\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\caption{The seven Grothendieck rings and one categorification of each.}
\label{tab:main}
\renewcommand{\tabularxcolumn}[1]{m{#1}}
\begin{tabularx}{\linewidth}{
@{}c c >{\centering\arraybackslash}m{0.35\linewidth}
  >{\raggedright\arraybackslash}X@{}}
\toprule
Ring & $\FPdim$ & Simple FP dimensions & A categorification\\
\midrule
$R_1$ & $12$ & $1,1,1,1,1,1,\sqrt3,\sqrt3$ & Pullback of $\TY(C_3)$ along $C_2^2\to C_2$\\
$R_2$ & $12$ & $1,1,1,1,1,1,\sqrt3,\sqrt3$ & Pullback of $\TY(C_3)$ along $C_4\to C_2$\\
$R_3$ & $12$ & $1,1,1,1,1,1,\sqrt3,\sqrt3$ & Crossed product of $\TY(C_3)$ by inversion\\
$R_4$ & $14$ & $1,1,1,1,1,1,1,\sqrt7$ & Tambara--Yamagami on $C_7$\\
$R_5$ & $24$ & $1,1,1,1,2,2,\sqrt6,\sqrt6$ & Diagonal product of $SO(3)_2$ and $\TY(C_2)$\\
$R_6$ & $24$ & $1,1,1,1,2,2,\sqrt6,\sqrt6$ & Diagonal product of a zesting of $SO(3)_2$ and $\TY(C_2)$\\
$R_7$ & $42$ & $1,1,1,3,3,\sqrt7,\sqrt7,\sqrt7$ & Dual of an $S_3$-extension of $\Vec_{C_7}$\\
\bottomrule
\end{tabularx}
\tabnote{Here $C_m$ denotes the cyclic group of order $m$.
The constructions are given in Sections~\ref{sec:one}--\ref{sec:three}.
The fusion rules are collected in Appendix~\ref{app:rules}.}
\end{table}
\endgroup

The possible ranks of the two components of the dimension grading
are $(5,3)$, $(6,2)$ and $(7,1)$. We use the integral classification
through rank five \cite{ABDP} in the first case. For the other two
cases we enumerate the candidate multiplication tables by the finite
search in Section~\ref{sec:search}.

At rank eight the leading terms of the dimension estimate in
\cite{WDL7} agree. Retaining the individual formal codegrees with
multiplicity gives a restriction on six unit fractions and leads
to Theorem~\ref{thm:bound}.

We also extend the induction pairing of \cite{WDL}. The grading
permutes the simple objects of $\Z(\B)$, where $\B$ is the integral
component. Induction in the full category determines the scalar
products of the multiplicity vectors with their permuted copies.
We combine the two pairings with the first two twist traces. At
dimension $210$ a single integer-valued character and a congruence
modulo five suffice.

\section{Preliminaries and the grading reduction}\label{sec:prelim}
\FloatBarrier
\subsection{The dimension grading}
All fusion categories are over $\CC$. We identify simple objects with
their classes in the Grothendieck ring. We denote the tensor unit by $1$
and the multiplicity of a simple object $X$ in $V$ by $[V:X]$.
We call an invertible simple object a line. The rank of $\C$ is
$\rk(\C)=|\Irr(\C)|$. A category $\C$ is strictly weakly integral if
$\FPdim(\C)=\sum_{X\in\Irr(\C)}\FPdim(X)^2$ is an integer and
some simple object has nonintegral Frobenius--Perron dimension.
We use the canonical positive spherical structure of a weakly integral
category \cite{ENO}, so that $\dim X=\FPdim(X)$.

\begin{proposition}\label{prop:grading}
Let $\C$ be strictly weakly integral of rank eight. Its canonical
dimension grading is a $C_2$-grading $\C=\B\oplus\M$ with $\B$ integral.
The pair $(\rk(\B),\rk(\M))$ is $(5,3)$, $(6,2)$ or $(7,1)$.
\end{proposition}

\begin{proof}
Write $D=\FPdim(\C)$. The canonical dimension grading \cite[Theorem 3.10]{GN} has
elementary abelian $2$-group $E$, integral neutral component $\B$ of rank $r$ and
dimension $d$, and components of equal dimension $d$. In each other component the
simple dimensions are $a_i\sqrt{s}$ with $a_i$ positive integers and $s>1$
square-free. Distinct components have distinct square classes.

If $|E|=8$, all components have rank one, which is impossible. If $|E|=4$ and
$r\ge4$, at least two nonidentity components have rank one, again impossible. For
$r\le2$, $d\le2$ is too small. For $r=3$, $d=3$ or $6$ by \cite{ABDP}. Avoiding
two singletons requires ranks $1,2,2$ outside $\B$. Both pairs would require $d=6$
and $s=3$.

Thus $E=C_2$ and $\C=\B\oplus\M$, with $D=2d$. For $r\le3$ we have $d\le6<2(8-r)$.
For $r=4$ the list \cite{ABDP} gives $d=4,10,12$. Only $12=3(1+1+1+1)$ works, with
even ring $K_0(\Rep(A_4))$. For each odd simple $U$, both $UU^*$ and $U^*U$ are
the sum of the three invertibles, so these fix $U$ on both sides. For distinct
$U,V$, $U^*V$ contains no line and is simple of dimension three. This contradicts
$\dim\End(U^*V)=\dim\Hom(UU^*,VV^*)=3$.
The assertion follows.
\end{proof}

\subsection{Induction to the center}
Let $r=\rk(\B)$, $d=\FPdim(\B)$, $D=2d$, and call the simples of $\B$ even and
those of $\M$ odd. Write $F:\Z(\C)\to\C$ for the forgetful functor and $I$ for its
right adjoint. By \cite[Section~2]{WDL} and adjunction,
$FI(X)=\sum_{Y\in\Irr(\C)}YXY^*$ and
$[FI(X):X']=\dim\Hom_{\Z(\C)}(I(X),I(X'))$. Write
\[
 I(1)=\bigoplus_i n_iA_i,\qquad b_i=\dim A_i,\qquad v_{iX}=[F(A_i):X].
\]
The constituents have twist one. Since $FI(1)=\Omega=\sum_Y YY^*$ is even, every
$F(A_i)$ is even. Hence $b_i$ is integral, and $v_{i1}=n_i$. Write $q_X=\dim X$.

\section{A dimension bound from six reciprocals}\label{sec:bound}
\subsection{The twist estimate}
\begin{lemma}\label{lem:twist}
For a nonunit simple $X$ of dimension $q_X$, we have
\begin{equation}\label{eq:r1}
S(X)=\sum_i b_i v_{iX}\le B_D(q_X)=\frac{Dq_X(q_X+1)}{3q_X+1}.
\end{equation}
For $X\not\simeq X^*$ one can use $Dq_X/3$. The same bounds hold if we count any
chosen subset of the simple constituents of $I(X)$ of twist one, with
multiplicity.
\end{lemma}
\begin{proof}
We recall the argument of \cite[Lemma~3.1]{WDL7}. Let $w_j$ be dimensions with
multiplicity and $z_j$ twists for the constituents of $I(X)$ outside the chosen
twist-one subset. Denote the contribution of the subset by $S$. By the first two
indicator formulas \cite{NS} their zeroth, first and second moments are $Dq_X-S$,
$-S$ and $D\nu_2(X)-S$. Cauchy--Schwarz applied to $\Re z_j$ gives
$2S^2\le(Dq_X-S)(Dq_X+D\nu_2(X)-2S)$.
Use $\nu_2(X)\le1$, or zero in the non-self-dual case.
\end{proof}

\subsection{The formal codegrees}
\begin{theorem}\label{thm:bound}
For a strictly weakly integral fusion category of rank eight, the integral
component of its canonical grading satisfies $d\le315$.
\end{theorem}
\begin{proof}
By \cite[Remark 2.11 and Theorem 2.13]{Ostrik}, the simple modules of the
complexified based ring index these labels, $n_i$ is the module dimension and
$f_i=D/b_i$ the formal codegree. The central element $\Omega$ acts by $k_i=n_i
f_i$ on the module. Each $f_i$ is a rational algebraic integer, hence a positive
integer. The dimension character and its sign change on the odd part give two
labels with $n_i=b_i=1$. Omit both and repeat each $k_i$ exactly $n_i^2$ times,
giving six integers $k_1',\ldots,k_6'\ge2$. Put $H=\sum_j 1/(k'_j)^2$. Then
\[
 \sum_{j=1}^6\frac1{k'_j}=1-\frac1d,\qquad
 4d^2H-2(d-1)=\sum_i b_i(b_i-n_i).
\]
By adjunction and the fact that the images $F(A_i)$ lie in $\B$,
\[
 \sum_i b_i(b_i-n_i)=\sum_{X\in\Irr(\B)\setminus\{1\}}q_X S(X).
\]
These identities use $\sum_i n_i^2=8$, $\sum_i n_ib_i=D$ and
$n_i^2/k_i^2=b_i^2/D^2$. The function $x(\sqrt{x}+1)/(3\sqrt{x}+1)$ is concave on
$x>0$. Jensen's inequality as in \cite[Section~5]{WDL7} and \eqref{eq:r1} give
\begin{equation}\label{eq:r2}
H\le\frac{1-1/d}{2}\left(\frac{t+1}{3t+1}+\frac1d\right),
 \qquad t=\sqrt{(d-1)/(r-1)}.
\end{equation}
If $d\ge316$, then $t>7$ and $H<C=(4/11+1/316)/2$. A reciprocal $u\le1/23$ gives
$H\ge u^2+(315/316-u)^2/5>C$. Thus $2\le k'_j\le22$. Among sorted sextuples with
reciprocal sum in $[315/316,1)$ and $H\le C$, only $(4,5,5,8,9,9)$ and
$(4,5,6,6,8,11)$ remain. They force $d=360,1320$ and both fail \eqref{eq:r2} even
at $r=7$. Function \texttt{cutoff} checks these fractions exactly. Thus $d\le315$.
\end{proof}

\section{The integral component and the finite search}\label{sec:search}
\subsection{The action on the nonintegral simples}
The following identities hold for all three rank distributions. Let $R=K_0(\B)$
and put $\Omega_0=\sum_{X\in\Irr(\B)}XX^*$. For an even simple $X$, put
$(L_X)_{ij}=[XM_j:M_i]$ on the odd simples. If their dimensions are $\sqrt s\,v$
then $L_X v=q_Xv$ and $L_X^t=L_{X^*}$. The right action is obtained from $L_{X^*}$
by permuting the odd labels by duality. Reciprocity gives
\begin{equation}\label{eq:r3}
[M_iM_j^*:X]=(L_X)_{ij},\qquad
 [\Omega:X]=[\Omega_0:X]+\Tr(L_X),\qquad
 \sum_X q_XL_X=s vv^t.
\end{equation}
The last identity follows by taking the dimension of $M_iM_j^*$. In the rest of
this section assume $r=6$ or $7$.

\subsection{One odd simple}
For $r=7$ write $\M=\langle N\rangle$. The rules are forced by \eqref{eq:r3}. We have
\[
 N^*=N,\quad XN=NX=q_XN,\quad N^2=\sum_X q_XX,\quad \dim N=\sqrt d .
\]
In particular $d$ is nonsquare and $\Omega=\Omega_0+\sum_X q_XX$.

\subsection{Two odd simples}
For $r=6$ let $v=(a,b)^t$ with $1\le a\le b$ and $d=s(a^2+b^2)$. The common
invariant lines $\CC v$ and $v^\perp$ give
\begin{equation}\label{eq:r4}
L_X=q_X P+\lambda_X(1-P),\qquad P=vv^t/(a^2+b^2).
\end{equation}
The other character $\lambda$ is integral by the trace, and differs from the
dimension character by \eqref{eq:r3}. Its values satisfy $|\lambda_X|\le q_X$ by
positivity and the positive eigenvector. All these matrices are symmetric. Duality
can exchange the two odd labels only if $a=b$, when that exchange commutes with
every $L_X$. Hence the right and left actions coincide and the odd products
commute. In particular the full ring is commutative exactly when $R$ is.

\subsection{Recovering the spectrum of the neutral Casimir}
For a one-dimensional character $\chi$ of $R$, $\sum_X\chi(X^*)X$ acts by
$f_\chi=\sum_X|\chi(X)|^2$ on $\chi$ and by zero elsewhere. By \eqref{eq:r3},
multiplication by $\Omega$ on the even regular module replaces $d$ by $2d$, and
for $r=6$ also replaces $f_\lambda$ by $2f_\lambda$. Each replacement affects one
occurrence, since the corresponding character occurs once in the even regular
module. On the odd module we get another copy of each replacement.
Consequently the six integers in \eqref{eq:r2} are obtained from the spectrum of
$\Omega_0$ by dropping the Perron occurrence $d$ and, for $r=6$, replacing one
$f_\lambda$ by two copies of $\ell=2f_\lambda$.

A two-dimensional neutral module still contributes four entries.
Indeed, some full simple module must restrict to one containing this neutral
module, by restriction of the regular module. Since there are already two
one-dimensional full modules, the rank permits at most one two-dimensional block
and none larger. Its restriction is therefore the given neutral module.

The neutral spectrum consists of $n f$ repeated $n^2$ times per simple module of
degree $n$ and formal codegree $f$. Here $f\mid d$ by \cite{Ostrik} applied to the
integral category $\B$. The four entries for a two-dimensional module must be even
and divide $2d$. All other entries before the replacement divide $d$. These
observations justify the multiplicity flags in \texttt{target}, including
coincidences of eigenvalues.

We handle the pointed cases separately. The following finite computation covers
all nonpointed neutral rings of ranks six and seven. We give the search space, all
mathematical pruning rules and counts. The computation uses only integer and
rational arithmetic. See Appendix~\ref{app:computation}.

\subsection{Dimension types and cost of a multiplication table}
For each $r\le d\le315$ allowed by the odd dimension equation, enumerate the
sorted sextuples described above. At any step with $c$ entries left and unfilled
reciprocal sum $u$, the next denominator lies between $1/u$ and $c/u$. Check
\eqref{eq:r2} by comparing $y=(2d^2 H/(d-1)-1)/d$ with $(t+1)/(3t+1)$. For
$1/3<y<1$ this is $(3y-1)^2(d-1)\le(r-1)(1-y)^2$.

Enumerate $1=q_0\le\cdots\le q_{r-1}$ with $\sum q_i^2=d$. The number $g$ of lines
divides $d$ \cite{ENO}. A unique simple of dimension $x>1$ is fixed by all lines,
so $x^2\ge g$. Write $N_{ij}^k=[X_iX_j:X_k]$. With $K$ the candidate multiset of
neutral eigenvalues, we must have
\begin{equation}\label{eq:r5}
\sum_{ijk}(N_{ij}^k)^2=\Tr L^{\rm reg}_{\Omega_0}=\sum_{k\in K}k.
\end{equation}
Indeed $L^{\rm reg}_{X^*}=(L^{\rm reg}_X)^t$. Products involving a line contribute
$2gr-g^2$ in total. In any other product the number $c$ of lines is zero or the
order of a stabilizer, hence divides $g$ when positive. It vanishes for unequal
dimensions and equals $g$ for a unique simple multiplied by itself. For the
remaining dimension $q_iq_j-c$, minimize the sum of squares of multiplicities on
the non-lines by trying all decompositions. Add $c$ and minimize over allowed $c$.
Discard a type if these lower bounds already exceed \eqref{eq:r5}.

\subsection{Structure constants}
Choose an involution $i\mapsto i^*$ fixing $0$ and preserving dimensions. Up to
relabelling, one choice per number of transpositions in each equal-dimension block
suffices. Put $t_{ijk}=N_{ij}^{k^*}$. Identify entries under cyclic permutation,
duality with reversal, and also all permutations in the commutative case. Impose
\[
 t_{0ij}=\delta_{i,j^*},\qquad \sum_k q_k t_{ijk}=q_iq_j,
\]
and
\begin{equation}\label{eq:r6}
\sum_x N_{ij}^xN_{kl}^{x^*}=\sum_x N_{jk}^xN_{li}^{x^*}.
\end{equation}
The last equality is associativity paired against $X_l$. Function \texttt{rows}
picks an unfinished linear equation and tries every nonnegative solution for its
free entries. Zero residual forces zeros. It checks \eqref{eq:r6} as soon as the
four products are known and uses \eqref{eq:r5} to bound partial sums. The search
visits every possible completion because the recursive choice of equation only
changes the order of assignment.

Function \texttt{analyze} compares the first $r$ power sums of the actual and
candidate neutral spectra. This
suffices by Newton's identities. Check the commutativity flag. For $r=6$,
enumerate all integral characters in the box of \eqref{eq:r4} with
$2\sum_X\lambda_X^2=\ell$ and nonnegative integral $L_X$. Test every product for
multiplicativity. No rank-six or rank-seven ring is supplied to this step.

\subsection{A local test valid for both kinds of rings}
For a singleton or a group $J$ of nonunit even simples of one dimension $q$,
compute $m=\sum_{X\in J}[\Omega:X]$ by \eqref{eq:r3}. Each label $A_i$ supplies at
most $n_i\lfloor(b_i-n_i)/q\rfloor$ occurrences towards $m$, at cost $b_i/n_i$ per
occurrence in $\sum_{X\in J} S(X)$. Make a list of these costs, with the stated
capacities. If the list is too short or the $m$ cheapest costs exceed the sum of
the bounds \eqref{eq:r1}, discard the candidate. Each bound is rounded
down since $S(X)$ is integral. This is the test \texttt{quick},
following \cite[Lemma~3.2]{WDL7}. For fixed odd dimensions, relabelling the
even basis and transporting $\lambda$ gives the classes in Table~\ref{tab:search}.
\begin{table}[htbp]
\centering\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.15}
\caption{Enumeration of the neutral tables and the actions on the odd simples.}
\label{tab:search}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}crrrrrrr@{}}
\toprule
$r$ & $d$ values & Proposals & Types & Tensors & Matches & Local & Classes\\
\midrule
6 &29&204&40&34&40&26&8\\
7 &40&167&56&66&56&36&13\\
\bottomrule
\end{tabular*}
\end{table}
In Table~\ref{tab:search} the first two columns of counts include pointed
possibilities. A proposal records the six denominators, the repeated value for a
possible two-dimensional module and the marked value $\ell$ if present. Types
count nonpointed dimension lists satisfying the lower bound from \eqref{eq:r5}. Tensors count
labelled tables from \eqref{eq:r6} satisfying \eqref{eq:r5}, with the canonical
choices of duality. In the noncommutative search we allow all symmetries forced by
rigidity and filter out commutative answers at the matching stage. Matches include
the extra data in \eqref{eq:r4}. For $r=7$, the special dimensions in
Section~\ref{sec:one} account for nine classes. All other classes at both ranks
are commutative.

\section{The two induction pairings}\label{sec:paired}
\subsection{The action on the neutral center}
Suppose that $K_0(\C)$ is commutative and $r=6$ or $7$.
We extend the usual induction pairing in \cite[Section~2]{WDL}.
Let $F_0:\Z(\B)\to\B$ be the forgetful functor with right adjoint $I_0$. Write
$v_Y$ for the row of coefficients of $F_0(Y)$, including the unit. Let $\sigma$ be
the nonidentity element of $C_2$ acting on $\Z(\B)$ by braided autoequivalences
\cite[Theorems 3.3 and 3.5]{GNN}. It preserves dimensions and twists by uniqueness
of the positive spherical structure.

Every simple of $\Z(\C)$ has homogeneous underlying object. Indeed splitting it by
degrees respects half-braidings since $C_2$ is abelian. The even part of $\Z(\C)$
is the equivariantization of $\Z(\B)$ under this action. A fixed simple $Y$ gives
two lifts with row $v_Y$ and an orbit $\{Y,\sigma Y\}$ of size two gives one lift
with row $v_Y+v_{\sigma Y}$. This follows from the stabilizer description, since a
projective representation of $C_2$ has trivial multiplier up to cohomology.

Let $G$ and $G_{\C}$ be the induction Gram matrices in $\B$ and in $\C$ on the
even simples. By adjunction and commutativity they are multiplication by
$\Omega_0$ and $\Omega$ on $R$. View $q$ and $\lambda$ as columns and put
$K=G_{\C}-G$.
\begin{lemma}\label{lem:joint}
We have $G=\sum_Y v_Y^t v_Y$ and
\begin{equation}\label{eq:r7}
K=\sum_Y v_Y^t v_{\sigma Y}
 =\begin{cases}qq^t &r=7,\\ qq^t+\lambda\lambda^t&r=6.\end{cases}
\end{equation}
\end{lemma}
\begin{proof}
The first identity follows by decomposing the induced objects into simples. A
fixed orbit contributes $2v_Y^tv_Y$ to $G_{\C}$ and a two-element orbit
contributes the outer product of its row sum. The last equality is multiplication
by $\Omega-\Omega_0$ as computed in Section~\ref{sec:search}. Thus the mixed
pairing in \eqref{eq:r7} is known even though the permutation $\sigma$ is unknown.
\end{proof}
\subsection{Orbits meeting the induced unit}
Both induced units are multiplicity-free by commutativity and \cite{Ostrik}. In an
orbit of size two at most one simple can occur in $I_0(1)$, since otherwise the
lift contains the unit twice after forgetting. If $e$ of the $r$ constituents of
$I_0(1)$ are fixed, counting their lifts gives $r+e=8$. The unit is fixed. Thus
there is just one further fixed constituent when $r=6$, and none when $r=7$.

Let $u$ denote the row of this extra fixed constituent when present. Its dimension
is $b_*=2d/\ell$ in the notation of Section~\ref{sec:search}. To see this without identifying
individual characters, start with the multiset of dimensions of $I_0(1)$. Each
nonfixed constituent of dimension $b$ gives a label of dimension $2b$ in $I(1)$,
and each fixed one gives two of dimension $b$. After accounting for the unit, the
spectrum in Section~\ref{sec:search} prescribes the replacement of one $2b_*$ by
two $b_*$. This determines the dimension of the extra fixed object, even for
repeated dimensions.

For every remaining constituent choose a pair of rows $(v,w)=(v_Y,v_{\sigma Y})$
of equal dimension $b$, with unit multiplicities $1,0$. The dimensions $b=d/f$ are
now known. Omitting the unit coordinate, write $m_X=[\Omega_0:X]$ and regard the
shortened $q,\lambda$ as rows. Equation \eqref{eq:r7} in the unit column gives
\begin{equation}\label{eq:r8}
u+\sum v=m,\qquad u+\sum w=q+\lambda.
\end{equation}
Here and below omit $u,b_*,\lambda$ at rank seven. On the shortened rows
$v q^t=b-1$ and $w q^t=b$, while $u$ has remaining dimension $b_*-1$.

\subsection{Subtracting whole orbits}
\begin{lemma}\label{lem:psd}
After removing any whole orbits let $R_0,L$ denote the remaining sums for $G,K$ in
\eqref{eq:r7}. They are entrywise nonnegative. Both $A=R_0+L$ and $C=R_0-L$ are
positive semidefinite and $A_{ij}\ge |C_{ij}|$.
\end{lemma}
\begin{proof}
The nonnegativity follows from the two sums in \eqref{eq:r7}. For every real column $x$, 
\begin{equation}\label{eq:r9}
x^t(R_0\pm L)x=\tfrac12\sum_{Y\ {\rm remaining}}
          \big((v_Y\pm v_{\sigma Y})x\big)^2\ge0.
\end{equation}
This proves the assertion.
\end{proof}

A fixed row $u$ removes $2u^tu$ from $A$ and nothing from $C$. A pair removes
$(v+w)^t(v+w)$ and $(v-w)^t(v-w)$ respectively. We work on the nonunit principal
blocks.

Every orbit meeting $I_0(1)$ has twist one throughout, since $\sigma$
preserves twists. The proof of \eqref{eq:r1} works for
any subset of the twist-one summands. In $\B$ it therefore gives
\begin{equation}\label{eq:r10}
b_*u_X+\sum b(v_X+w_X)\le B_d(q_X),
\end{equation}
with $dq_X/3$ for a non-self-dual $X$. These inequalities extend the residual
induction pairing of \cite{WDL} and the first two twist moments of \cite{WDL7} to
a pair of categories.

\subsection{Finite search for paired rows}
Function \texttt{paired\_gram} tries every nonnegative fixed row and every
sequence of pairs satisfying \eqref{eq:r8}--\eqref{eq:r10}. Rows are bounded by
the remaining column totals. We visit increasing $b$, sorting pairs
lexicographically within each repeated dimension. The extra fixed row is invariant
under duality. For a dimension occurring once among the paired constituents both
rows must be invariant, since duality preserves the unit multiplicity and commutes
with $\sigma$. A branch also ends if the next dimension times the remaining total
in any column exceeds the remaining budget in \eqref{eq:r10}. All semidefinite
tests use exact Schur complements, requiring a zero row at a zero pivot.
\begin{table}[htbp]
\centering\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{3pt}
\caption{Paired rows remaining after the two induction tests.}
\label{tab:paired}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ccclcc@{}}
\toprule
$r$ & $d$ & $b_*$ & Paired dimensions & Dual pairs & Completions\\
\midrule
6&12&3&$1,2,2,3$&0&1\\
6&12&3&$1,1,3,3$&1 or 2&0 each\\
6&24&6&$2,3,6,6$&0 or 1&0 each\\
6&36&9&$4,4,9,9$&0 or 1&0 each\\
6&60&15&$5,12,12,15$&0&0\\
7&40&---&$2,2,5,10,10,10$&0 or 1&0 each\\
7&112&---&$7,16,16,16,28,28$&0&0\\
7&120&---&$10,15,20,20,24,30$&0&9\\
\bottomrule
\end{tabular*}
\end{table}
The fifth column of Table~\ref{tab:paired} counts dual pairs of distinct even
simples. The sole rank-six completion is identified up to relabelling in
Section~\ref{sec:two}. The nine arrays in the last line require one more test.

\subsection{The last nine arrays}
\begin{proposition}
No array in the last row of Table~\ref{tab:paired} is realized by a fusion
category with the prescribed grading.
\end{proposition}
\begin{proof}
The even dimensions are $1,1,4,4,5,5,6$. Write $g$ for the nontrivial line. Since
$g^2=1$, its second indicator is $\pm1$. Moreover $g$ fixes the unique simple of
dimension six, so its pointed subcategory has a rank-one module, trivializing its
associator. Hence $\nu_2(g)=1$. The second twist moment of $I_0(g)$ equals its
dimension $120$, so all its twists are $\pm1$. The first moment is zero. Exactly
$60$ units of dimension have each sign.

The missing positive contribution in the $g$ column is $16$ for six arrays and
$26$ for three. Enumerate all additional positive orbits meeting that column. A
simple of $\Z(\B)$ has integral dimension $b\mid120$ by \cite[Theorem
2.11(i)]{ENOW}. Try $b$ up to the missing contribution. Choose either a fixed row
or a pair of rows of dimension $b$, with no unit entries, meeting $g$ on at least
one side. Subtract their contributions to \eqref{eq:r9} and \eqref{eq:r10},
keeping repeated orbits as possibilities, until the missing contribution is zero.

Function \texttt{extra\_positive} finds five completions, all from the first
group. Each uses a fixed object of dimension ten and a pair of dimension six. Each
row is tested against the remaining budget for every nonunit column. For a pair it suffices that one row meets $g$, since $\sigma$ preserves
twists.

The five completed arrays agree on the entries needed below. For each there is a
simple $X$ of dimension five such that
\begin{equation}\label{eq:r11}
A_{gg}=C_{gg}=3,\qquad A_{gX}=5,\qquad B_{120}(5)-P_0=1.
\end{equation}
Here $P_0$ is the positive contribution already used in the column of $X$. These
facts are checked directly by \texttt{last\_column}. In particular
$B_{120}(5)=225$. For the entire induced object $I_0(X)$ let $P$ and $N$ be the
dimension contributions with twists $+1$ and $-1$, respectively, including
multiplicities. We have $P\ge224$.

From \eqref{eq:r11} we have $(R_0)_{gg}=3$ and $L_{gg}=0$. For each remaining
simple $Y$ put $c_Y=v_{Yg}+v_{\sigma Y,g}$. Since $\sum v_{Yg}^2=3$, each of the
entries in this sum is $0$ or $1$. Also $\sum v_{Yg}v_{\sigma Y,g}=0$ forces at
most one of $Y,\sigma Y$ to meet $g$. Thus $c_Y\in\{0,1\}$.

Every $Y$ with $c_Y=1$ has twist $-1$, since all positive orbits meeting $g$ were
removed and $\sigma$ preserves twists. Equation \eqref{eq:r7} gives
\[
 5=A_{gX}=\sum_{Y\ {\rm remaining}} c_Y v_{YX}.
\]
If $v_{YX}>0$, then $\dim Y\ge5$. It follows that
\begin{equation}\label{eq:r12}
N\ \ge\sum_{Y\ {\rm remaining}}c_Y v_{YX}\dim Y\ \ge25.
\end{equation}

Apply the same real-part Cauchy--Schwarz argument as in \eqref{eq:r1}, this time
after removing both signs. On the remaining labels of $I_0(X)$ the zeroth, first
and second twist moments have values $600-P-N$, $N-P$ and $120\nu_2(X)-P-N$. Using
$\nu_2(X)\le1$ gives
\[
 2(P-N)^2\le(600-P-N)(720-2P-2N).
\]
Equivalently $(1920-8P)N\le432000-1920P$. Since $224\le P\le225$ by \eqref{eq:r1}
applied to all twist-one terms, the coefficient is positive and the right side
divided by the coefficient is decreasing in $P$. Therefore $N\le15$, contradicting
\eqref{eq:r12}.
\end{proof}

\section{One nonintegral simple object}\label{sec:one}
Suppose that $r=7$. The preceding sections leave the pointed case
and nine classes of nonpointed tables, of dimensions $42,48,60,210$.
\subsection{The pointed case}
At $d=7$ the rules of Section~\ref{sec:search} are those of $\TY(C_7)$, giving
$R_4$. A symmetric bicharacter $(x,y)\mapsto e^{2\pi ixy/7}$ and parameter
$1/\sqrt7$ give a realization \cite{TY}.

\subsection{The rank-one module}
The action on $\M\simeq\Vec$ gives a fiber functor $\B\to\Vec$. Reconstruction
gives $\B\simeq\Rep(H)$ with $H$ a semisimple Hopf algebra of dimension $d$. The
dual category of this module is $\Rep(H^*)$ up to tensor-product convention. By
invertibility of the homogeneous bimodule \cite[Theorem 6.1]{ENOH} it agrees with
$\B$ up to reversal. Thus dimensions and subcategory data hold on both sides. See
also \cite[Section~2]{WDL}.

The special cases below use only the displayed properties of the output tables.
The function \texttt{manual} checks these before identifying isomorphic tables.

\subsection{Two classes of dimension 42}
The even ring has six lines and a single further simple $X$ with $X^2=\sum_g
g+5X$. The possible subcategory dimensions on either side are among $1,2,3,6,42$.
By \cite[Corollary 9.4]{ENOW}, $H$ is a split abelian extension coming from an
exact factorization with factors $K,L$ of orders multiplying to $42$. The two
group algebra quotients of $H$ and $H^*$ put $\Rep(K)$ and $\Rep(L)$ on the
respective sides. One order must be $42$ and the other $1$. Then one side is
pointed, a contradiction.

\subsection{Four classes of dimension 48}
The six simples with dimensions $1,1,1,1,2,2$ form a subcategory of dimension
$12$. The other simple $V$ has dimension six. We obtain Hopf quotients
$H\twoheadrightarrow K$ and $H^*\twoheadrightarrow L^*$ with $L\subset H$ and
$\dim L=\dim K=12$, by taking matrix coefficients of the two subcategories. Since
$L^*$ is noncommutative, $L$ is not cocommutative. If $L$ is
commutative, its simples are one-dimensional. Otherwise
\cite[Corollary 1.3]{Fukuda} gives $|G(L^*)|=4$. The remaining
eight dimensions in the sum of squares then give two simples of
dimension two. Thus every simple $L$-module has dimension at most two.

Write $\pi:H\to K$. As an $H$-module the regular representation is $K\oplus6V$,
with $K$ inflated via $\pi$. Restriction to $L$ and Nichols--Zoeller freeness
\cite{NZ} give
\[
 4\,\mathrm{Reg}_L=K|_L+6V|_L.
\]
If $\pi|_L$ has a nonzero kernel, some simple $L$-module $W$ does not factor
through its image, by semisimplicity. Then $4\dim W=6[V|_L:W]$, impossible for
$\dim W=1,2$. Thus $L\to K$ is an isomorphism. The trivial multiplicities give
$4=1+6[V|_L:1]$, again impossible.

\subsection{Two classes of dimension 60}
The even dimensions are $1,1,1,3,4,4,4$. For the simple $X$ of dimension three we
have $[\Omega:X]=8$. The six denominators are $4,6,6,6,6,15$. The unique label of
dimension eight is self-dual. Its image cannot contain $2X$ since that leaves,
after the unit, one nontrivial line, and these lines are dual to one another.
Every further occurrence costs at least $120/6=20$. Thus
$S(X)\ge8+7\cdot20=148>B_{120}(3)=144$.
\subsection{The integral ring of dimension 210}
The following obstruction depends only on the neutral ring. In particular,
it does not require a choice of fiber functor.

\begin{proposition}\label{prop:210}
Suppose a commutative integral fusion ring has dimension vector
$q=(1,5,5,5,6,7,7)$ and formal codegrees $210,5,5,6,7,7,7$.
Then the ring admits no categorification over $\CC$.
\end{proposition}

\begin{proof}
Suppose that $\B$ is such a categorification. It is simple.
Indeed the dimension of a fusion subcategory divides $210$ and has
the form $1+25i+36j+49k$ with $0\le i\le3$, $0\le j\le1$ and
$0\le k\le2$. Only $1$ and $210$ are possible.

We first show that $\Z(\B)$ is simple, following the argument of
\cite[Theorem~9.12]{ENOW}. A nontrivial proper fusion subcategory,
or its M\"uger centralizer, would give one of dimension at most $210$.
Its image under $F_0$ would generate a nontrivial fusion subcategory
of $\B$. Indeed, a central simple whose image is a sum of units would
occur in $I_0(1)$ with multiplicity equal to its dimension, and this
induced unit is multiplicity-free with only one constituent of dimension
one. This also shows that the center has only one invertible object,
since every invertible forgets to the unit. Hence the restriction of
$F_0$ is dominant and, by the dimension
bound, an equivalence. This would give a braiding on $\B$.

By simplicity such a braiding would be nondegenerate or symmetric.
The first case would require $25\mid210$ by
\cite[Theorem~2.11(i)]{ENOW}. In the second case the underlying fusion
category is $\Rep(G)$ for a group of order $210$ by Deligne's theorem \cite{Deligne}.
The sign of the regular action is a nontrivial linear character,
since an involution acts by $105$ transpositions. This contradicts
the dimension vector. Thus $\Z(\B)$ is simple. In particular it has
no simple of prime-power dimension greater than one by
\cite[Corollary~7.2]{ENOW}.

Let $\chi$ be the unique character of formal codegree six. Galois
conjugation permutes the characters and sends
$\sum_X\chi(X)\chi(X^*)$ to the corresponding formal codegree.
Thus $\chi$ has rational values, which are integers since they are
eigenvalues of integral matrices. We have $\chi(1)=1$,
$\chi^t\chi=6$ and $q^t\chi=0$ by character orthogonality. The six
nonunit entries have square sum five. An entry of absolute value two
would leave just one other nonzero entry, which is impossible since
$2\cdot5-7>1$. Thus five entries are signs. Reducing $q^t\chi=0$
modulo two shows that the zero occurs at dimension six. The equation
$5(\pm1\pm1\pm1)+7(\pm1\pm1)=-1$ now gives
\[
 \chi=(1,-1,-1,-1,0,1,1)^t.
\]

For each $Y\in\Irr(\Z(\B))$, put
\[
 b_Y=\dim Y,\qquad a_Y=\chi(F_0(Y)).
\]
The center is integral and $b_Y\mid210$ by
\cite[Theorem~2.11(i)]{ENOW}. The two vectors $q$ and $\chi$ are
congruent modulo six. Thus $a_Y\equiv b_Y\pmod6$. Using the
induction pairing in $\B$, we obtain
\begin{equation}\label{eq:210mom}
 \sum_Y a_Y^2=36,\qquad \sum_Y b_Y a_Y=0,\qquad
 \sum_{Y\subset I_0(1)}a_Y=6.
\end{equation}
Indeed, multiplication by $\Omega_0$ has eigenvector $\chi$ with
eigenvalue $f_\chi=6$. The first two sums are
$\chi^tG\chi$ and $q^tG\chi$, with $\chi^t\chi=6$ and $q^t\chi=0$.
The last sum equals $\chi(\Omega_0)$.

The constituents of $I_0(1)$ have dimensions
$1,42,42,35,30,30,30$. The unit contributes $a_1=1$, so all other
$|a_Y|$ are strictly smaller than six. The congruence forces $a_Y=0$
at dimensions $42$ and $30$. It follows that the unique constituent
of dimension $35$ has $a_Y=5$. Removing the induced unit leaves
\begin{equation}\label{eq:210rem}
 \sum_{Y\not\subset I_0(1)}a_Y^2=10,\qquad
 \sum_{Y\not\subset I_0(1)} b_Ya_Y=-176.
\end{equation}

Reduce the second sum modulo five. A remaining simple with $5\nmid b_Y$
has dimension in $\{6,14,21,42\}$, by the prime-power exclusion
and uniqueness of the invertible object. Since $|a_Y|\le3$ and
$a_Y\equiv b_Y\pmod6$, the only nonzero contributions come from
\[
 (b_Y,a_Y)=(14,2),\ (21,3),\ (21,-3).
\]
The square sum in \eqref{eq:210rem} permits at most two terms of the
first kind or one of the latter two kinds, without mixing the kinds.
The possible residues are therefore $0,3,1,2$. But $-176\equiv4\pmod5$,
a contradiction.
\end{proof}

The unique remaining table of dimension $210$ has the required
dimensions and codegrees. As a check, \texttt{manual} also recovers
$\chi$ from its norm and orthogonality and tests every basis product.
Thus $R_4$ is the only possibility with one nonintegral simple.
\section{Two nonintegral simple objects}\label{sec:two}
We now assume $r=6$. The two odd simples are denoted by $M_0,M_1$.
We first recall a fact also needed in Section~\ref{sec:three}.
\subsection{A fact about cyclic pointed components}
We use \cite[Corollary 1.2, Theorem 1.3 and Proposition 10.8]{ENOH}. A faithful
$U$-grading over $\Vec_K$ gives a homomorphism to $\BrPic(\Vec_K)$. For $K=C_p$,
$p$ an odd prime, this group is the orthogonal group of the hyperbolic plane
$K\oplus\widehat K$. In coordinates preserving the quadratic form $xy$, its
matrices are
\[
 \begin{pmatrix}b&0\\0&b^{-1}\end{pmatrix},\qquad
 \begin{pmatrix}0&b\\b^{-1}&0\end{pmatrix}
 \quad (b\in\mathbb F_p^\times).
\]
The axes are the two isotropic lines. The diagonal elements give the graph
bimodules of automorphisms, of rank $p$. The other elements have rank one and
invert the diagonal subgroup by conjugation. The associator of a pointed category
on a subgroup fixing a simple object is cohomologically trivial there, since the
action on that simple is a rank-one module.

\subsection{The pointed neutral case}
The even group $G$ is $C_6$ or $S_3$. Both odd dimensions are $\sqrt3$. For each
$M_i$, $M_iM_i^*$ is the sum of its left stabilizer, hence the stabilizer is the
unique $K=C_3$. The right stabilizer is the same. Write $\bar g\in G/K=C_2$ and
index the two objects by $C_2$. The rules forced by reciprocity are
\[
 gM_i=M_i g=M_{i+\bar g},\qquad M_i^*=M_{i+t},\qquad
 M_iM_j=\sum_{\bar g=i+j+t} g,\qquad t\in C_2.
\]
For $C_6$ both choices occur. Take $U=C_2\times C_2$ or $C_4$, with a quotient
$\pi:U\to C_2$. In $\TY(C_3)\boxtimes\Vec_U$ keep the simples $(Y,u)$ of matched
degrees $|Y|=\pi(u)$. The even group is $C_3\times\ker\pi$, and duality on the two
odd lifts is fixed or exchanged. These are $R_1,R_2$.

For $S_3$ and $t=1$, the four blocks $K,G\setminus K,\{M_0\},\{M_1\}$ give a
$C_4$-grading over $\Vec_K$, with a rank-one generator. Its square is the graph of
inversion on $K$, since the other even coset acts by conjugation. This contradicts
the matrix description above. For $t=0$, take the crossed product of $\TY(C_3)$ by
inversion. Inversion preserves the bicharacter and the parameter, so in the usual
skeletal formulas it relabels the associators and squares to the identity. The
even group is $S_3$ and both odd objects are self-dual. This realizes $R_3$.

\subsection{The nonpointed case of dimension 12}
The only nonpointed possibility in Table~\ref{tab:paired} is $K_0(\Rep(S_3\times
C_2))$ with basis $1,g,u,gu,P,uP$, where $g$ is the sign, $u$ the extra line and
$P$ the two-dimensional standard representation. The values of $\lambda$ are
$(1,-1,1,-1,0,0)$. Thus $g$ exchanges the $M_i$, $u$ fixes them, $PM_i=M_0+M_1$,
and
\[
 M_iM_j=(1+u)g^{i+j+t}+P+uP,\qquad M_i^*=M_{i+t}.
\]
Take the matched-degree product of either category in \cite[Theorem 3.1]{WD} with
$\TY(C_2)$. The even ring is as above, and each odd simple of dimension $\sqrt3$
is paired with the unique one of dimension $\sqrt2$. Their products give $R_5,R_6$
for $t=0,1$ respectively.
\section{Three nonintegral simple objects}\label{sec:three}
At rank five, \cite[Theorem~1.1]{ABDP} gives the possible dimensions
$5,8,14,20,21,24,60$. Solving $d=s(a^2+b^2+c^2)$ leaves
\[
 \begin{array}{c|l}
 d & (s\mathrel{,}(a,b,c))\\ \hline
 21 &(7,(1,1,1))\\
 24 &(2,(2,2,2))\\
 60 &(2,(1,2,5)),\ (5,(2,2,2)),\ (10,(1,1,2)).
 \end{array}
\]
\subsection{Exclusion at dimension 60}
Here $\B$ has the based ring of $\Rep(A_5)$ and is simple, since fusion
subcategories of a group representation category correspond to quotients. Hence
$\B\simeq\Rep(A_5)$ by \cite[Theorem 9.12]{ENOW}. For $G=A_5$, the indecomposable
module $\M$ is $\Rep^\alpha(H)$ for $H\le G$ \cite[Section~7.12]{EGNO}. Its dual tensor
category is equivalent to $\B$ up to reversal. It contains $\Rep(H)$ on the
identity double coset, since the two multipliers cancel. Simplicity rules out
$1<H<G$. At $H=1$ the dual is pointed. At $H=G$ ordinary projective dimensions
form a positive common eigenvector for the module action, and their squares sum to
$|G|$. The categorical dimensions are the same by Perron uniqueness and equal
normalization. This contradicts nonintegrality.

\subsection{Exclusion at dimension 24}
Both even rings have dimensions $1,1,2,3,3$ on $1,g,Y,Z,W$, with $g^2=1$, $gY=Y$,
$gZ=W$, $Y^*=Y$ and $\{Z,W\}$ duality-stable. Every odd dimension is $2\sqrt2$.
Write $J$ for the all-ones matrix of size three. All row and column sums of $L_X$
equal $q_X$. By \eqref{eq:r3},
\[
 8J=1+L_g+2L_Y+3(L_Z+L_W).
\]
If $L_g=1$, then $L_Z=L_W$. Reduction modulo three and the row sums give $L_Y=J-1$
and $L_Z=L_W=J$. Thus $M_iM_j^*=Y+Z+W$ for $i\ne j$, and likewise $M_j^*M_k=Y+Z+W$
for $j\ne k$. The action of this sum on either side is $3J-1$ by duality. For
distinct $i,j,k$, associativity would give $3\sum M_l-M_k=3\sum M_l-M_i$.

Otherwise $L_g$ exchanges indices $1,2$. The first two rows of $L_Y$ agree.
Symmetry and row sums force its upper $2\times2$ block to consist of ones, with
last row $(0,0,2)$. At entry $(3,1)$ the displayed identity gives $8=6(L_Z)_{31}$,
impossible.

\subsection{A sign at dimension 21}
Now $\B\simeq\Rep(\Gamma)$, $\Gamma=C_7\rtimes C_3$ nonabelian, by \cite[Theorem
6.3]{EGO}. The odd dimensions are $\sqrt7$. Among the lines $1,g,g^2$ exactly one
occurs in $M_iM_i^*$ by reduction modulo three. Both line actions are therefore
free and transitive. They commute, so label $M_i$ by $i\in C_3$ with
$gM_i=M_{i+1}$ and $M_i g=M_{i+\epsilon}$, $\epsilon=\pm1$. Each of the
degree-three simples $Z,Z^*$ acts on both sides by $J$ since it is fixed by $g$.
We determine the sign next.

\subsection{Changing the even category by a cyclic subgroup}\label{subsec:cyclic}
\begin{lemma}\label{lem:sign}
Suppose a group $H=\langle h\rangle=C_3$ of lines with trivialized associator acts
freely and transitively on each side of the three odd simples, all of
dimension $\sqrt7$, with relative sign $\epsilon$. Form $A=\bigoplus_{h'\in H}h'$ with
group multiplication. The category of $A$-bimodules inherits the two degrees. Its
odd part still has three simples of dimension $\sqrt7$, and the subgroup $\widehat
H$ has the same sign.
\end{lemma}
\begin{proof} The $H\times H$-orbit under $(a,b):M\mapsto h^aMh^b$ has stabilizer generated by $(-\epsilon,1)$. A bimodule on this orbit is specified by a projective representation of the stabilizer on the multiplicity space at one base point. Indeed, transport along chosen orbit representatives identifies the other spaces with it. Compositions differ by the stabilizer action and the scalar multiplier of the chosen identifications. Conversely this transport induces a bimodule from a projective representation. A cyclic stabilizer has trivial Schur multiplier, so there are three one-dimensional choices. Underlying dimensions are divided by $\dim A=3$ in the dual category.

For $\eta\in\widehat H$, use the invertible bimodule $A_\eta$ with right
multiplication twisted by $h^a\mapsto\eta(h)^a h^a$. Tensoring it on the left
twists the left action by $\eta^{-1}$, while tensoring on the right twists the
right action by $\eta$. Thus the generator $(-\epsilon,1)$ acquires factors
$\eta(h)^\epsilon$ and $\eta(h)$ respectively. Both actions are transitive and the
relative sign is unchanged. These statements are independent of the choice of a
base point or of a scalar trivialization of the multiplier.
\end{proof}
\subsection{Forcing inversion}
In $\Rep(\Gamma)$ the algebra on the three lines is $\mathrm{Fun}(\Gamma/C_7)$ by
Fourier transform. Even bimodules are equivariant bundles on $(\Gamma/C_7)^2$ with
convolution. Orbits are indexed by the difference $j\in C_3$ and stabilizers are
$C_7$. Their product is $(\lambda,j)(\mu,k)=(\lambda(j\cdot\mu),j+k)$ on
$\widehat{C_7}\rtimes C_3$. This is a nonabelian pointed even group. The three
lines $A_\eta$ give a complement.

With this pointed even group, every odd simple has left and right stabilizer the
unique subgroup $K$ of order seven by \eqref{eq:r3}. The adjoint subcategory is
$\Vec_K$ with trivializable associator. The universal grading group has order six.
Its even subgroup of order three acts nontrivially on $K$, so maps injectively to
the diagonal group of Section~\ref{sec:two}. The three odd simples are singleton
components, hence map to antidiagonal elements. Conjugation inverts the even
subgroup. Thus for a complement generator $h$ and any odd degree $x$ we have
$xh=h^{-1}x$ in the grading group. This forces $\epsilon=-1$, also in the original
category.

Duality now commutes with translation on $C_3$, so is the identity. Consequently
the remaining products in $R_7$ are
\[
 gM_i=M_{i+1},\quad M_i g=M_{i-1},\quad M_iM_j=g^{i-j}+Z+Z^*.
\]
Restriction to $C_7$ and the two orbits on its nontrivial characters give
$Z^2=Z+2Z^*$ and $ZZ^*=1+g+g^2+Z+Z^*$.

\subsection{Constructing the ring of dimension 42}
Embed $S_3$ in $\BrPic(\Vec_{C_7})$ by sending a rotation to
$\operatorname{diag}(2,4)$ over $\mathbb F_7$ and a reflection to the coordinate
swap. The first obstruction in \cite[Theorem 1.3]{ENOH} vanishes since
$H^3(S_3,\mathbb F_7^2)=0$ by coprimality. The second lies in
$H^4(S_3,\CC^\times)=0$ by restriction and transfer to the two cyclic Sylow
subgroups. Thus an extension exists. Its even components are pointed and form a
nonabelian group of order $21$, since the rotation acts nontrivially on $C_7$. Its
reflection components each have one simple of dimension $\sqrt7$.

Choose a complement $H$ of order three. To trivialize its associator we can twist
the extension by a normalized $3$-cocycle pulled back along the grading. Indeed
$H$ maps isomorphically to the rotation subgroup, and restriction from
$H^3(S_3,\CC^\times)$ onto $H^3(C_3,\CC^\times)$ is surjective. Restriction after
transfer is the sum of the identity and inversion actions. Inversion acts
trivially on $H^4(C_3,\ZZ)$ since it squares the sign on the degree-two generator.
Multiplication by two is invertible on $C_3$.

Take the bimodule category of Section~\ref{subsec:cyclic} for this $H$ with its
regular algebra, using relative tensor product. Even double cosets consist of $H$
and two free $H\times H$-orbits of size nine, since the complement is
self-normalizing. They give three lines and two simples of dimension three. Thus
the even category is $\Rep(\Gamma)$ by \cite{EGO}. The odd calculation of
Section~\ref{subsec:cyclic} gives the three objects and sign $-1$. This realizes
$R_7$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Proposition~\ref{prop:grading} it suffices to treat $r=7,6,5$.
Sections~\ref{sec:one}--\ref{sec:three} give and realize $R_4$,
then $R_1,R_2,R_3,R_5,R_6$, and finally $R_7$.
In the order $R_1,\ldots,R_7$ the self-dual counts are $4,2,6,2,8,6,4$.
Together with total dimension they distinguish all seven rings.
The products in Appendix~\ref{app:rules} show that precisely $R_3$
and $R_7$ are noncommutative.
\end{proof}

\section{The integral case}\label{sec:int}
In this section all simple dimensions are integers. We consider every
faithful grading by a nontrivial finite group. We first reduce to two
components and then work with the ring without a specified grading.
Write $D_m$ for the dihedral group of order $m$.

\begin{theorem}\label{thm:int}
The integral part of the list consists of the eighteen rings in Table~\ref{tab:int}.
Thirteen of them are commutative.
\end{theorem}

\begin{table}[htbp]
\centering\small
\caption{Integral rings. The ranks refer to a choice of $C_2$-grading.}
\label{tab:int}
\begin{tabular}{@{}ccclrr@{}}
\toprule
Ranks & $2d$ & Odd dimensions & Neutral ring & Total & Comm.\\
\midrule
$(4,4)$ &8 & $1,1,1,1$ & pointed &5&3\\
 &20 & $1,1,2,2$ & $\Rep(D_{10})$ &4&2\\
 &24 & $1,1,1,3$ & $\Rep(A_4)$ &2&1\\
$(5,3)$ &48 & $2,2,4$ & $\Rep(S_4)$ &2&2\\
$(6,2)$ &36 & $3,3$ & $\Rep(A\rtimes C_2)$, $|A|=9$ &4&4\\
$(7,1)$ &32 & $4$ & $\Rep(D_{16})$ &1&1\\
\midrule
&&&Total&18&13\\
\bottomrule
\end{tabular}
\tabnote{An entry $\Rep(G)$ specifies its Grothendieck ring.
The group $C_2$ acts on $A$ by inversion. The last line uses a
nontrivial Hopf algebra as neutral model.}
\end{table}

\subsection{Why two components suffice}
The order of a grading group is at most eight. Each nontrivial group
of such order admits a quotient of prime order $p$. Coarsen the grading
along that quotient. Let $r$ be its neutral rank. The trace of the
automorphism given by multiplying degree $j$ by $\exp(2\pi i j/p)$
is nonnegative. In fact permuted simple matrix blocks contribute zero
and an invariant block contributes $|\Tr U|^2$, where $U$ is a unitary
implementing the automorphism. Consequently $r\ge 8-r$ for $p=2$.
For $p=3$ the other ranks agree by duality and do not exceed $r$.
For $p=5,7$ every nonidentity degree has rank one or two unless a
dual pair has rank at least three, which would require at least nine
simples for $p=5$ and more for $p=7$.

For $p=7$ the only pattern is $(2,1^6)$, with $d=2$, which cannot
be the square of an integer. For $p=5$ the patterns are $(4,1^4)$
and $(2,2,2,1,1)$ up to ordering. The latter fails for the same
reason. In the former the rank-four list \cite{ABDP} forces $d=4$
among $4,10,12$. The rank-one module trivializes the associator on
the group $A$ of order four. The resulting homomorphism
$C_5\to\BrPic(\Vec_A)$ must be nontrivial since the regular module
has rank four. By \cite[Corollary 1.2]{ENOH} the target is the
orthogonal group of $A\oplus\widehat A$ with its hyperbolic form.
For $A=C_4$, reduction modulo two has a $2$-group kernel and image
of order dividing six. For $A=C_2^2$, an element of order five
would act irreducibly over $\mathbb F_2$ and freely on the nine
nonzero isotropic vectors. Both are impossible.

For $p=3$ the pattern $(4,2,2)$ requires a sum of two squares among
$4,10,12$. A line in any nonidentity component identifies that
component with the neutral one by tensoring. Hence both squares would
have to be at least four, which is impossible. In type $(6,1,1)$ the
integer $d$ is a square. The proof of Theorem~\ref{thm:bound} works
with three dimension characters, one for each grading character.
The five remaining reciprocal integers have sum $1-1/d$. Their
second moment is bounded using $D=3d$ and $FI(1)\subset\B$ as before.
Cauchy--Schwarz gives
\[
 \frac{1-1/d}{5}\ \le\
 \frac{1}{3}\left(\frac{t+1}{3t+1}+\frac1d\right),
 \qquad t=\sqrt{(d-1)/5}.
\]
This fails at $16$ and the sides are respectively increasing and
decreasing. The only smaller possibility is $d=9$, with five lines
and one doublet, impossible since the number of lines must divide nine.
This proves the reduction.

\subsection{An odd line and the equal-rank cases}
For $r=4$ we have $d<16$ by \cite{ABDP}, so there is an odd line
$t$. Write $\alpha$ for conjugation by $t$ on the neutral basis and
$z=t^2$. Then
\[
  tx=\alpha(x)t,\qquad (xt)(yt)=x\alpha(y)z .
\]
For $d=4$ all objects are invertible. This gives the group rings
of $C_8,C_4\times C_2,C_2^3,D_8,Q_8$, realized by pointed categories.
For $d=10$ the neutral ring is that of $D_{10}$. Its unique nontrivial
line is the sign $g$. The two doublets can be fixed or exchanged
and $z=1,g$ independently. For $d=12$ the neutral ring is that
of $A_4$. The action on the three lines is trivial or inversion,
and the three-dimensional object is fixed. In the inversion case
$\alpha(z)=z$ forces $z=1$. In the trivial case replacing $t$ by
a multiple by an even line sets $z=1$.

Here are explicit realizations. For $A_4$ take crossed products using
the identity or conjugation by a transposition in $S_4$. On
$D_{10}=\langle a,s\mid a^5=s^2=1,\ sas=a^{-1}\rangle$, the
automorphism $a\mapsto a^2$, $s\mapsto s$ exchanges the doublets.
Its square is conjugation by $s$. The intertwiner given by $s$
identifies the square of the pullback with the identity functor.
It is coherent because $s$ is fixed. This and the trivial action
give the two crossed products with $z=1$. The central sign with
its symmetric half-braiding generates $\Inv\Z(\Rep(D_{10}))=C_2$,
since the group has trivial center. In either crossed product change
the multiplication equivalence on the two odd degrees by this central
object. It represents the nonzero class of $H^2(C_2,C_2)$, and
$H^4(C_2,\CC^\times)=0$ gives an associator by
\cite[Theorem 1.3]{ENOH}. This realizes $z=g$.

\subsection{Three odd simples}
By \cite{ABDP}, $d$ lies in the list
$5,8,14,20,21,24,60$. The only sum of three squares of integers
at least two is $24=4+4+16$. Both neutral rings at $24$ have
basis $1,g,P,Z,W$ of dimensions $1,1,2,3,3$ with $gP=P$, $gZ=W$
and $P^2=1+g+P$. The two rings differ in whether $Z^*=Z$ or $W$.

Let $M_0,M_1,M_2$ have dimensions $2,2,4$. If $g$ fixes both
doublets, $M_0M_0^*=1+g+P$ and $M_0M_1^*=2P$. This already
exceeds the dimension of $PM_0$ by reciprocity. Thus $g$ exchanges
them. Now $M_0M_0^*=1+Z$ after relabelling. In particular $Z$ is
self-dual, selecting the ring of $S_4$. The upper left blocks of
$L_P,L_Z$ follow from $M_0M_1^*=g+W$ and $M_1M_1^*=1+Z$.
Symmetry and the dimension vector give
\[
 L_P=\begin{pmatrix}0&0&1\\0&0&1\\1&1&1\end{pmatrix},
 \qquad L_Z=\begin{pmatrix}1&0&1\\0&1&1\\1&1&2\end{pmatrix},
 \qquad L_W=L_gL_Z .
\]
All these matrices commute with the exchange of the doublets. Either
choice of odd duality gives the same right and left actions. Apply
\eqref{eq:r3} to recover the odd products.

For existence take the inverse image of the rotation group $S_4$
in $\mathrm{SU}(2)$. In its representation category the central
involution gives the grading. The defining doublet $V$ is self-dual,
$V\otimes V^*=1+Z$ with $Z$ the irreducible rotation representation,
and $gV\ne V$. Moreover $PV$ is simple, since
$\dim\Hom(PP^*,VV^*)$ is one.
These three objects exhaust the odd dimension. For the second ring
multiply odd-odd products by $g$. More explicitly, in the symmetric
category put $U\star V=g^{ij}\otimes U\otimes V$ in degrees $i,j$,
using exponents modulo two. Move the copies of $g$ to the left and
contract pairs by the usual isomorphism $g^2\simeq1$. These
identifications satisfy the pentagon by symmetry, since the
self-braiding of $g$ is trivial and the contractions are associative.
The dual of an odd $V$ becomes $gV^*$.

\section{Integral extensions with one or two odd simples}\label{sec:large}
\subsection{The two finite searches}
The proof of Theorem~\ref{thm:bound} uses integrality of the
neutral dimensions and a $C_2$-grading. It applies to the present
integral categories without change. So do the local tests and
Section~\ref{sec:paired}. In Section~\ref{sec:search} set $s=1$.
For $r=7$ require $d$ to be a square. For $r=6$ require
$d=a^2+b^2$ with $2\le a\le b$. In particular a pointed neutral
category is impossible in either case.

\begin{lemma}\label{cl:int}
After the paired induction test the only possibilities for $(d,q)$
are
\[
 \begin{array}{cclc}
 r&d&q&\text{classes before odd duality}\\\hline
 7&16&(1,1,1,1,2,2,2)&2\\
 6&18&(1,1,2,2,2,2)&2\\
 6&72&(1,1,1,1,2,8)&1 .
 \end{array}
\]
All the neutral tables in the display are commutative.
\end{lemma}

\begin{proof}[Computer-assisted proof]
For each admissible spectrum we enumerate the neutral products,
the odd actions and the paired induction rows, as described in
Sections~\ref{sec:search} and~\ref{sec:paired}. The identities for
the odd dimensions above exhaust the extra restrictions used in
passing to integer dimensions. The program \texttt{integral.py}
runs the enumeration twice, with
and without the type-cost lower bound. In the first run the counts
in order are as follows.
\begin{center}\small
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
$r$ & $d$'s & Spectra with flags & Types & Tensors & Matches & Local & Classes\\
\midrule
7&4&20&4&20&20&16&4\\
6&9&49&10&11&13&13&4\\
\bottomrule
\end{tabular}
\end{center}
In the second run the numbers of types are eight and thirty-two,
respectively, with the same local classes. In the order of the
program the terminal counts of paired arrays are $(3,3,0,0)$ and
$(1,1,1,0)$. These numbers count possible rows. They carry no
multiplicity in the count of rings. Projecting the nonempty
arrays to their neutral tables gives the displayed five classes.
\end{proof}

\subsection{The four rings of dimension thirty-six}
The two neutral rings at $d=18$ are the representation rings of
$A\rtimes C_2$ for $A=C_9$ and $C_3^2$, with the inversion action.
Write the lines as $1,g$ and the other objects as $X_a=X_{-a}$
for $0\ne a\in A$. With $X_0=1+g$ the products are
$gX_a=X_a$, $X_aX_b=X_{a+b}+X_{a-b}$. In both cases
$\lambda=(1,-1,0,0,0,0)$ and both odd dimensions are three.
With indices in $C_2$ the full rules are
\[
 gM_i=M_{i+1},\qquad X_aM_i=M_0+M_1,\qquad
 M_iM_j=g^{i+j+e}+\sum_{a\ne0\,/\,\pm} X_a ,
 \qquad e\in C_2 .
\]
Here the middle formula uses $a\ne0$. All products commute.

Choose a nondegenerate symmetric bicharacter on $A$. Inversion
preserves it and gives a tensor action on the Tambara--Yamagami
category of $A$, fixing its noninvertible simple $m$. In the usual
model \cite{TY} act by permuting summands and take the coherence
for the square to be $(-1)^e$ on $m$ and the identity on the even
part. This is an invariant monoidal automorphism of the identity,
so defines an action. Equivariantization gives the two lifts of $m$
with scalars $\pm i^e$. On the unit summand of $m^2$ their product
gives the displayed power of $g$. The nonzero orbits give all the
$X_a$, each once.

\subsection{Excluding dimension one hundred and forty-four}
The last rank-six candidate has four lines forming $C_2^2$,
a doublet $P$ and an object $Y$ of dimension eight. In the notation
$R=\sum_{g\in\Inv(\B)}g$, its products are
\[
 gP=P,\quad gY=Y,\quad P^2=R,\quad PY=2Y,\quad Y^2=R+2P+7Y .
\]
Some line exchanges the two odd simples, since the second character
in \eqref{eq:r4} takes values $1,-1,-1,1$ on the lines. We prove
that such a module category cannot exist.

\begin{lemma}\label{lem:72}
Every fusion category with this neutral ring is an equivariantization
of a pointed category of dimension nine by $Q_8$.
\end{lemma}
\begin{proof}
We give details to ensure that an iterated equivariantization may
indeed be combined here. Each category of dimension $72,36,18$ is
solvable by \cite[Theorem 1.6]{ENOW}. If its adjoint subcategory is
the whole category, its last solvability step must be an
equivariantization by a group of prime order. Such a step gives a
central Tannakian subcategory whose forgetful functor is fully
faithful. In the three cases below the only possible prime is two.

The displayed square of $Y$ gives $\B_{\rm ad}=\B$. Write
$\B=\mathcal D^{C_2}$. The category $\mathcal D$ has four lines and
two objects of dimension four. Indeed, a pair interchanged by the
central sign comes from a single fixed simple of the same dimension. A simple fixed by the sign comes from an orbit
of two simples of half its dimension. This follows from the
stabilizer description since $H^2(C_2,\CC^\times)=0$.
For either four-dimensional object $V$, the number of lines in
$VV^*$ is positive and divisible by four. Thus it is four and
$VV^*$ contains a four-dimensional constituent as well.
Consequently $\FPdim(\mathcal D_{\rm ad})\ge20$. It divides $36$,
so $\mathcal D_{\rm ad}=\mathcal D$.

Write $\mathcal D=\mathcal E^{C_2}$. The four lines fix both
four-dimensional objects. Hence $\mathcal E$ has two lines and
four doublets. Each doublet times its dual contains both lines,
by parity, and a doublet. The adjoint dimension is at least six
and divides eighteen. It is even and cannot be six, since another
component of dimension six could not consist entirely of doublets.
Thus $\mathcal E_{\rm ad}=\mathcal E$. A third step gives
$\mathcal E=\mathcal F^{C_2}$ with $\mathcal F$ pointed of dimension
nine.

When $\mathcal L_{\rm ad}=\mathcal L$, any line has at most one
central lift up to isomorphism. Two half-braidings would differ by
a tensor automorphism of the identity, trivial on the adjoint
subcategory. In $\mathcal E$ the two lines therefore have unique
central lifts and form the canonical Tannakian category. This
subcategory of the center is invariant under the action defining
$\mathcal D$. Its equivariantization embeds in $\Z(\mathcal D)$:
the equivariant half-braidings are morphisms of equivariant objects.
The forgetful functor on this subcategory remains fully faithful.
Both lines are fixed and each has two lifts. This gives a central
Tannakian category on all four lines of $\mathcal D$. Indeed its
symmetric fiber functor is obtained by forgetting equivariance and
using the previous symmetric fiber functor. Uniqueness of the
central lifts again makes it invariant under the action defining
$\B$. Repeat the construction to obtain a central $\Rep(K)$ of
dimension eight, fully faithfully embedded in $\B$. Its image
consists of the four lines and $P$, so $K$ is nonabelian.

By de-equivariantization \cite[Section 2]{GNN}, $\B=\mathcal A^K$
for a category $\mathcal A$ of dimension nine. Every orbit of
nonunit simples of $\mathcal A$ contributes at least one simple
outside $\Rep(K)$, and there is only $Y$. If that orbit has size
$m$, its stabilizer has order $8/m$ and has just one irreducible
projective representation for the relevant multiplier, of degree
$\sqrt{8/m}$. Thus $m=2$ or $8$ (the alternatives $1,4$ would
give nonintegral degrees). If $m=2$ the two nonunit objects have equal
dimension two by $1+2x^2=9$, contradicting the integral rank-three
list \cite{ABDP}. Thus $\mathcal A$ is pointed by $1+8x^2=9$.
We obtain a free action on the eight nonidentity
elements. Every involution acting freely there is inversion, since
the underlying group of order nine is abelian and $x\alpha(x)$ is
fixed. The nonabelian group $K$ has a unique involution and is $Q_8$.
\end{proof}

\begin{proof}[Exclusion of the candidate]
By \cite[Proposition 5.4]{ENOW} an indecomposable module over
$\mathcal A^{Q_8}$ is $\mathcal N^H$ for $H\le Q_8$ and an
$H$-equivariant indecomposable $\mathcal A$-module $\mathcal N$.
Its underlying set of simple labels before equivariantization is a
transitive set for the group of order nine, of size $1,3$ or $9$.
The lines from $\Rep(Q_8)$ act by tensoring the projective
stabilizer representations with restricted characters. They preserve
each $H$-orbit. Since a line exchanges the two odd labels, there
can be only one orbit. Its size divides $|H|$, hence it is one.

Now $H$ must have exactly two irreducible projective representations
for a common multiplier. All subgroups of $Q_8$ have trivial Schur
multiplier. For $Q_8$ itself, lift the two generators to $A,B$,
scale $A$ so that $BAB^{-1}=A^{-1}$, then scale $B$ so that
$B^2=A^2$. Conjugation by $B$ gives $A^4=1$, proving the assertion.
The proper subgroups are cyclic. Thus $H$ has to be the central
$C_2$. Every linear character of $Q_8$ is trivial there. This
contradicts the exchange of the odd labels.
\end{proof}

\subsection{The ring of dimension thirty-two}
Both surviving rank-seven neutral candidates have line group $C_2^2$
and three doublets. In one all simples are self-dual, in the other
two doublets are mutually dual. The module of rank one gives a fiber
functor on $\B$. Write $\B\simeq\Rep(H)$ for the reconstructed
semisimple Hopf algebra. Since the odd bimodule is invertible, its
dual category, $\Rep(H^*)$ up to reversal, has the same based ring
up to reversal. Hence both $H$ and $H^*$ have four grouplikes.
Neither is a group algebra. By \cite[Table 1]{Kashina} the unique
possibility is $H_{C:\sigma_1}$, whose representation ring is that
of $D_{16}$. This selects the self-dual case. The extra simple $N$
has dimension four and satisfies
\[
 XN=NX=(\dim X)N,\qquad N^2=\sum_X(\dim X)X .
\]

We verify the extra symmetry required to construct the extension.
In the presentation of \cite[Section 3, Case C]{Kashina} use
$E_{pqj}=e_{p,q}t^j$ for $p\in C_4$, $q,j\in C_2$. Put
$\zeta=\exp(2\pi i/16)$, with binary exponents represented by $0,1$.
The product and coproduct are
\begin{align*}
 E_{pqj}E_{rsk}
 &=\delta_{q,s}\delta_{p,(-1)^jr+js}\,
   \zeta^{2qjk}E_{p,q,j+k},\\
 \Delta E_{pqj}
 &=\sum_{r+(-1)^s a=p,\ s+b=q}
       \zeta^{-4jsa}E_{rsj}\otimes E_{abj}.
\end{align*}
Here $e_{p,q}$ is the delta function on $D_8$,
$1_H=\sum_{p,q}E_{pq0}$ and
$\varepsilon(E_{pqj})=\delta_{p,0}\delta_{q,0}$.
Define
\[
 \langle E_{pqj},E_{rsk}\rangle
  =\tfrac14\delta_{q,k}\delta_{j,s}\zeta^{4pr+qj}.
\]
The form is symmetric and nondegenerate by the four Fourier blocks.
For $x=E_{pqj},y=E_{rsk},z=E_{abl}$ the pairing of $x\otimes y$
with $\Delta z$ vanishes unless $q=s=l$ and $b=j+k$ in $C_2$.
The remaining sum over $h\in C_4$ is
\[
 \frac{\zeta^{4pa+q(j+k)}}{16}
 \sum_{h\in C_4}\zeta^{4h(r-(-1)^jp-qj)} .
\]
Here $j+k$ in the exponent is the ordinary integer sum.
The constraint $r=(-1)^jp+qj$ is exactly the product constraint.
As $j+k=(j+k\bmod 2)+2jk$, the value is $\langle xy,z\rangle$.
The unit pairs by the counit. Symmetry gives the other Hopf identity.

Thus we have a symmetric Hopf isomorphism $\Gamma:H^*\to H$ by
inverting the pairing. A nonzero cointegral $\lambda$ is two-sided
and $\lambda(\Gamma(\lambda))\ne0$ since $\Gamma(\lambda)$ is a
nonzero integral. Rescale to make this scalar one. The distinguished
grouplike is the unit and $S^2=1$. Theorem 2.5 and Proposition 3.25
of \cite{DR} give a rigid extension with even part $\Rep(H)$ and odd
part $\Vec$. This gives precisely the ring of dimension $32$ in Table~\ref{tab:int}.

\begin{proof}[Conclusion of Theorem~\ref{thm:int}]
Counting the cases gives $5+4+2+2+4+1=18$. Among the pointed rings
two are noncommutative. The exchange on $D_{10}$ gives two more,
and inversion on the lines of $\Rep(A_4)$ gives one. All the
remaining rules commute. Distinctness after forgetting the grading
is also checked in Appendix~\ref{app:catalog}.
\end{proof}

\section{Non-weakly integral categories}\label{sec:nwi}
For the rest of the main text assume $\FP(\C)\notin\ZZ$ and a
nontrivial faithful grading. As before, isomorphisms may forget the
grading. In this part we use $D$ for a neutral global dimension
in a specified embedding. We use row matrices for the action on the
odd labels, transposed from the convention in
Section~\ref{sec:search}.
\begin{theorem}
\label{main}
The Grothendieck rings of
rank-eight fusion categories with nonintegral total FP dimension
and a nontrivial faithful grading are precisely
the twenty-six rings in Table~\ref{tab} and the three rings in
Section~\ref{other}. There are eighteen commutative rings and eleven
noncommutative rings.
\end{theorem}

Write $\B=\C_e$ for the neutral component. In a two-component grading
write $X_0=1,X_1,\ldots$ for its basis and $M_0,M_1,\ldots$ for the odd
basis. Put $(L_i)_{ab}=[X_iM_a:M_b]$ and $M_a^*=M_{p(a)}$.
The remaining products are determined by rigidity,
\begin{equation}\label{rec}
 [M_aX_i:M_b]=(L_{i^*})_{p(a),p(b)},\qquad
 [M_aM_b:X_i]=(L_i)_{p(b),a}.
\end{equation}
The matrices in Table~\ref{tab} are printed by rows. Four consecutive
digits in the last column give $p(0),p(1),p(2),p(3)$.
The letters C and N indicate commutativity and noncommutativity.
The number after the dot distinguishes actions on the same neutral ring.

\begin{table}[ht]
\centering
\caption{The twenty-six rings of type $(4,4)$.}\label{tab}
\resizebox{\textwidth}{!}{%
\begin{tabular}{lllll}\toprule
Ring & $L_1$ & $L_2$ & $L_3$ & Dualities\\\midrule
\texttt{FZ.1} & \texttt{0001/0010/0110/1001} & \texttt{0100/1000/0001/0010} & \texttt{0010/0001/1001/0110} & \texttt{0123C, 1032C} \\
\texttt{FF.1} & \texttt{0001/0010/0110/1001} & \texttt{0100/1100/0011/0010} & \texttt{0010/0011/1111/0110} & \texttt{0123C, 0321N} \\
\texttt{A.1} & \texttt{0100/1101/0011/0111} & \texttt{0001/0111/0101/1111} & \texttt{0010/0011/1100/0101} & \texttt{0123C} \\
\texttt{N3.1} & \texttt{0100/0010/1000/0001} & \texttt{0010/1000/0100/0001} & \texttt{0001/0001/0001/1113} & \texttt{0213C} \\
\texttt{N3.2} & \texttt{0100/0010/1000/0001} & \texttt{0010/1000/0100/0001} & \texttt{1111/1111/1111/1110} & \texttt{0123N} \\
\texttt{N6.1} & \texttt{0100/0010/1000/0001} & \texttt{0010/1000/0100/0001} & \texttt{0001/0001/0001/1116} & \texttt{0123N, 0213C} \\
\texttt{N6.2} & \texttt{0100/0010/1000/0001} & \texttt{0010/1000/0100/0001} & \texttt{1112/1112/1112/2223} & \texttt{0123N, 0213C} \\
\texttt{N6.3} & \texttt{0100/0010/1000/0001} & \texttt{0010/1000/0100/0001} & \texttt{2221/2221/2221/1110} & \texttt{0123N, 0213C} \\
\texttt{Q10.1} & \texttt{0100/1000/0001/0010} & \texttt{0001/0010/0111/1011} & \texttt{0010/0001/1011/0111} & \texttt{0123C, 0132N, 1023N, 1032C} \\
\texttt{Q11.1} & \texttt{0100/1000/0001/0010} & \texttt{0010/0001/0111/1011} & \texttt{0001/0010/1011/0111} & \texttt{0123N, 0132C, 1023C, 1032N} \\
\texttt{Q20.1} & \texttt{0100/1000/0001/0010} & \texttt{0001/0010/0122/1022} & \texttt{0010/0001/1022/0122} & \texttt{0123C, 1023N} \\
\texttt{E.1} & \texttt{0001/0010/0110/1001} & \texttt{0011/0101/1011/1111} & \texttt{1111/1011/1112/1122} & \texttt{0123C} \\
\texttt{E.2} & \texttt{0001/0010/0110/1001} & \texttt{0100/1110/0121/0010} & \texttt{0010/0121/1231/0110} & \texttt{0123C} \\
\texttt{H.1} & \texttt{0100/1001/0011/0111} & \texttt{0010/0011/1111/0112} & \texttt{0001/0111/0112/1122} & \texttt{0123C} \\
\bottomrule\end{tabular}}
\end{table}

Here FZ and FF refer to $\Fib\boxtimes\Vec_{C_2}$ and
$\Fib\boxtimes\Fib$. In each case the first nonunit basis element is the
Fibonacci generator of the first factor, the second is the nonunit
generator of the other factor, and the third is their product.
A is the adjoint subcategory of $\mathrm{SU}(2)_7$ with labels $0,2,4,6$.
For $\mathrm{N}c$ the ordered basis is $1,g,g^2,X$ with
$g^3=1,\ gX=Xg=X,\ X^2=1+g+g^2+cX$.
For $\mathrm{Q}ce$ the basis is $1,g,X,Y$ with
\[
 g^2=1,\quad gX=Xg=Y,\qquad X^2=g^e+c(X+Y).
\]
E and H denote the even part of $E_8$ and the rank-four Haagerup even
part. All their basis elements are self-dual. In lexicographic order
$111,112,113,122,123,\allowbreak133,222,223,233,333$ the coefficients
$[X_iX_jX_k:1]$ are respectively
$\mathtt{1000111123}$ and $\mathtt{0011111122}$.

\section{Rank patterns and a dimension estimate}
Each component has the same FP dimension $d=\FP(\B)$, so $d$ is
irrational. The dimension character of $\B$ and its conjugates act on
every component. Their eigenvectors are independent. Thus every
component has rank at least two, and the order of the grading group is
at most four. For order two or three, scaling the components by a
primitive character defines an automorphism of the complexified
Grothendieck algebra. A cycle of distinct matrix blocks contributes
zero to its trace. A fixed block contributes the squared absolute value
of the trace of a unitary implementing the finite-order automorphism.
Dual components have the same rank. It follows that the possibilities are
\[
 (2,2,2,2),\quad(4,2,2),\quad (6,2),\quad (5,3),\quad(4,4).
\]

We recall the sphericalization construction of \cite{ENO}.
Choose a lift of each simple object, compatibly with duality.
Setting the negative lift $\epsilon$ of the unit equal to $1$ and to
$-1$ gives the usual and the signed multiplication tables.
The latter has the same parities and is bounded entrywise in absolute
value by the former. The two complex algebras are semisimple.
Let $D$ be the global dimension of $\B$ in a largest real embedding.
Every formal codegree $f$ of either neutral algebra lies in the field $K$
of the spherical dimensions of the neutral lifts, and $D/f$ is an
algebraic integer. Indeed the corresponding codegree upstairs is $2f$
and the associated summand of the induced unit has dimension $D/f$ by
\cite[Theorem 2.13]{Ostrik}. Its image under the forgetful functor proves
the field assertion. In particular $d$ divides $D$. The field $K$ is
totally real and abelian. In particular $r\le D\le d$, where
$r=\rk\B$. For the lower bound, each nonzero lifted dimension is
an algebraic integer, so the mean of the squares of its conjugates
is at least one by the arithmetic--geometric mean inequality.
For the upper bound use FP dominance on each lift in every embedding.
We use the $d$-number property of formal
codegrees from \cite{OF}.

\begin{lemma}\label{mom}
For a cyclic grading of order $\ell$ (including $\ell=1$), put
$b=\ell\sum f^{-2}$ for the full ordinary algebra and $b_s$ for
the analogous signed sum. Count each irreducible representation once.
If $r$ is the neutral rank, then
\begin{align}
 (1-b)T&\ge (3b-1)D-4b+2/D,\qquad T\ge(2b_s-1)D,\label{mom1}\\
 b&\le \frac{1+2/D+\sqrt{(r-1)/(D-1)}}{3+\sqrt{(r-1)/(D-1)}},
 \qquad T\le 1+\sqrt{(r-1)(D-1)}.\label{mom2}
\end{align}
\end{lemma}
\begin{proof}
Write $\widetilde\C$ for the sphericalization and use the normalized
modular matrix $S$ and the twist matrix $\Theta$ of its center.
Thus $S_{0A}=\dim(A)/(2\ell D)$. Each grading character gives a
central lift $J$ of the unit. The canonical central lift of
$\epsilon$ has dimension $-1$ and twist $-1$. For an invertible
central object $U$ put
$\mu_U(A)=S_{UA}/(\dim(U)S_{0A})$. Restrict to $\mu_J=1$ for every
$J$ and split this set according to $\mu_\epsilon=\pm1$.
Orthogonality of the rows indexed by $J,\epsilon J$ gives total
squared dimension $2\ell D^2$ in each sector. Use these squared
dimensions as weights and normalize each sector to mass one.

The first moment on the positive sector vanishes since translation
by $\epsilon$ negates the twist there. Translation by the grading
characters cancels the first moment outside the restricted set.
The Gauss sum of the center is $2\ell D$, so the first moment on
the negative sector is $1/D$. To compare the second moments use
\[
 S\Theta^2 S=S^2\Theta^{-1}S\Theta^{-2}S\Theta^{-1}.
\]
The $(0,\epsilon J)$ entry on the left is minus the complex conjugate
of the $(0,\epsilon J^{-1})$ entry on the left, since
$\theta_{\epsilon J}=-1$. Averaging over $J$ gives equality of
the real parts of the two normalized second moments.
By the indicator formula of \cite{NS} their common value is $T/D$.
Indeed character averaging restricts the underlying simples to the
neutral component. Its two lifts of each simple contribute the
same product of dimension and indicator, since their dimensions
and their second indicators change sign together. Thus $T$ is a
sum of neutral lifted dimensions with coefficients of absolute
value at most one and unit coefficient one.

For a constituent $A_V$ of the induced unit corresponding to an
irreducible representation $V$ of the lifted ring, the central
character formula in \cite[Theorem 2.13]{Ostrik} gives
\[
 \mu_J(A_V)=1,\qquad
 \mu_\epsilon(A_V)=-\chi_V(\epsilon)/\dim V.
\]
Here the image of a central object $U$ acts on $V$ by
$S_{U A_V}/S_{0 A_V}$. The translates by $\epsilon$ are disjoint
from the original constituents, since forgetting the induced unit
gives a sum of $Y Y^*$, none containing $\epsilon$. Both members
of each pair have dimension $\ell D/f$. The original has twist
one and its translate has twist $-\mu_\epsilon(A_V)$. This gives
mass at least $b$ at twist one in the negative sector and at least
$b_s$ at twists of square one in the positive sector.

In the negative sector remove mass $b$ at one. Cauchy--Schwarz for
$x=\Re\theta$ gives
\[
 (1/D-b)^2\le(1-b)((1+T/D)/2-b).
\]
In the positive sector use $\Re(\theta^2)\ge-1$ on the remaining
mass. These two estimates give \eqref{mom1}. Cauchy--Schwarz for
the $r-1$ nonunit dimensions gives the upper bound on $T$.
Substitution into the first inequality of \eqref{mom1} gives
$b(3D-4+T)\le D+T-2/D$, and hence \eqref{mom2}.
\end{proof}

For any pseudounitary category of dimension $\Delta$ we will also use
the following direct consequence of the same argument. If $X\ne1$
is simple of dimension $x$, then in $I(X)$ the total dimension at
twist one is at most
\begin{equation}\label{cap}
 \Delta x(x+e)/(3x+e),\qquad e=[X:X^*].
\end{equation}
Here $I$ is the right adjoint of the forgetful functor $F$ from the
center. The two moments used are zero and $\nu_2(X)\Delta$.

\subsection{A finite bound}
Put $a=1/D$ and let $\bar a$ be its Galois average.
For a root of unity $w$ let $p,q$ denote the means of $\Re w,\Re w^2$
over the subgroup fixing $\Q(D)$, and $m$ the unrestricted mean of
$\Re w$. We use the tests in Appendix~\ref{app:catalog} for
\begin{equation}\label{gauss}
 m-p\le C(3+4p+2q)-\lambda(1+2p).
\end{equation}
In degree two one can use $C=5,2,1$ respectively for squarefree
radicands in $\{2,5\},\{3,6\}$ and the remaining cases.
In degree three use $5,3,2,1$ for conductors $7,9,13$ and the
remaining cases. In degree four use $5$ in the biquadratic case and
$10$ in the cyclic case. The coefficient $\lambda$ is zero except
for the real cyclotomic fields of conductors 7 and 20, where it is
$2$ and $17/10$, respectively.
For order $h$ the character expansion gives
$|p|\le(1+3\sqrt h)/\varphi(h)$, and the same bound for $q$ with
$h$ replaced by $h/\gcd(h,2)$. These estimates suffice above 1350,
by direct substitution up to 14000 and the elementary upper envelope
for $h/\varphi(h)$ at products of consecutive primes thereafter.

For clarity, the finite check uses the following rational enclosures.
Set $P_h=(1+3\lceil\sqrt h\rceil)/\varphi(h)$,
$Q_h=P_{h/\gcd(h,2)}$ and $M_h=1/\varphi(h)$. The inequalities
\[
 3-4P_h-2Q_h\ge P_h+M_h,\quad
 5(3-4P_h-2Q_h)\ge 2+5P_h+M_h
\]
suffice for all the constants used here. Beyond 14000, both $P_h$
and $Q_h$ are below $0.23$. To see this, bound $n/\varphi(n)$
for $n\ge7000$ by its value at the last primorial not exceeding $n$.
Up to $30030$ use $2310/\varphi(2310)$ and $n\ge7000$.
At subsequent primorials the increase by $p/(p-1)$ is more than
offset by the factor $1/\sqrt p$. Order three gives equality in
\eqref{gauss}. This leaves 330 orders up to 14000. Enumerate subgroups
of index $j\in\{2,3,4\}$ in the unit group containing $-1$ and all
$j$th powers. For the two exceptional fields also test the preimage
of $\{\pm1\}$ modulo the gcd of the order and the conductor.
In total 7040 cosets are tested.

For each cosine reduce the argument to $[0,\pi]$. With scale $10^{15}$
round $\pi$ down to 15 decimals, truncate the argument and then the
absolute Taylor terms of degrees $2,4,\ldots,32$ recursively towards
zero. The argument error is at most two scale units. From degree four
on the ratio of successive absolute terms is at most $\pi^2/12$,
and from degree six on it is at most $\pi^2/30$. Thus the errors from
truncating the terms sum to less than 40 scale units. The omitted
tail is at most $\pi^{34}/34!$. Truncating to scale $10^9$ gives an
error below $2\cdot10^{-9}$ per cosine. All comparisons hold after
allowing this error with the unfavorable sign.

Galois symmetry \cite[Theorem II]{DLN} sends $S_{0A}^2$ to
$S_{0,\widehat\sigma A}^2$ and
$\theta_{\widehat\sigma A}=\sigma^2(\theta_A)$. The character
ratios defining the trivial grading sector and the two signs are
preserved there. Reindexing therefore gives the inverse Galois
action on the twists while keeping the weights fixed.

In the applications of this estimate $(r,\ell)=(4,1)$ or
$r\ell=8$ with $\ell=2$. The $\ell$ extensions of the FP character
have codegree $\ell d$ and use $1/d$ of the reciprocal sum.
Since $\sum_V\dim(V)/f_V=1$ and
$\sum_V(\dim V)^2=r\ell$, Cauchy--Schwarz gives
$b\ge b_*=(1-1/d)^2/3$. Remove exactly $b_*$ at twist one
in the negative sector. Averaging \eqref{gauss} with the remaining
weights yields
\[
 \bar a-a\le C(3+4a+2T/D-9b_*)-\lambda(1+2a-3b_*).
\]
Here $1+2a-3b_*\ge0$ and $3-9b_*\le6/d\le6/D$.
Using \eqref{mom2} now gives
\begin{equation}\label{finite}
 \bar a-a\le C(12/D+2\sqrt{(r-1)/D}).
\end{equation}

\section{Neutral rank four and equal ranks}
\begin{lemma}\label{four}
The non-weakly integral neutral rings of rank four are the ten
rings used in Table~\ref{tab}.
\end{lemma}

\begin{proof}[Computer-assisted proof]
The two neutral algebras
are commutative by their dimension and the existence of a linear
character. If the codegree $d$ is repeated, equality with the FP
bound forces the phases of another character to define a nontrivial
grading. Indeed the sum of squared absolute values attains the
FP bound term by term. Equality in the triangle inequality on
each product makes the phases multiply on its entire support.
Each component has rank at least two by the dimension character
argument, so the two ranks are two. The neutral category is
nonpointed and has the Fibonacci fusion rule by \cite{O2}.
On the two odd simples the Fibonacci matrix has dimension ratio
$\phi=(1+\sqrt5)/2$.
Equality of component dimensions forces the smaller dimension
to be one. Its square is the neutral unit, giving FZ.
Otherwise the field of the ordinary dimension character is $\Q(d)$,
since a conjugate character fixing $d$ would repeat its codegree.
In particular $\Q(d)\subseteq K$. The $[K:\Q]$ distinct conjugates
of the signed dimension character occupy as many character slots.
The codegrees in these slots are the conjugates of $D$, taken
with their field multiplicities, even if $D$ generates a proper
subfield. This distinction will be useful in the search.

For a spectrum of four codegrees write the polynomial as
$t^4-St^3+Et^2-Zt+Z$. Its form follows from the reciprocal sum one.
The Casimir matrix $\Omega$ is the Gram matrix of the stacked
multiplication matrices. Hence $S_s\le S$ and
$(S_s,E_s,Z_s)\equiv(S,E,Z)\pmod4$ by Cauchy--Binet.
For the neutral calculation use $\ell=1$, so $b=1-2E/Z$.
If $[K:\Q]=4$, then $\bar a=1/4$ and $D\le21000$.
For degree three the fourth signed codegree $A$ is integral and
$\bar a=(1-1/A)/3\ge1/6$, giving $D\le11800$.
These bounds follow by solving
$\bar a D\le 1+C(12+2\sqrt{3D})$ with $C=10,5$, respectively.
For degree two let $t$ be the sum of the reciprocals of the two
conjugates of $D$. If $D\ge500$ then $t\ge1/6$.
Indeed two integer denominators with reciprocal sum strictly
less than one have sum of reciprocals at most $5/6$. Otherwise
the complementary pair has integral sum $L$ and product $M$ with
$M\mid L^2$. As $M\mid(M-L)^2$, the inequality $0<t<1/6$ gives
$M>36$ and $b_s\ge t^2+(1-t)^2-2/M-2/D$, contradicting
Lemma~\ref{mom}. Thus $D\le45000$ and its quadratic norm is at most
$540000$. For $D<500$ use $D^2$ as an upper bound on the
norm. Otherwise the smaller conjugate is at most $2/t\le12$.

\smallskip
\noindent\emph{Bounds and pairing of orbits.}
For a quartic orbit write $D_1,\ldots,D_4$ for the four codegrees
and use the three quantities
\[
 j_{ab|cd}=(D_aD_b+D_cD_d)/\sqrt Z .
\]
Each summand is an algebraic unit, since its square is a product
of ratios of conjugates of a $d$-number. Thus $j_i\ge2$ and
\[
 \sum j_i=E/\sqrt Z,\qquad \sum_{i<k}j_i j_k=S-4,\qquad
 \prod j_i+4\sum j_i=\sqrt Z+S^2/\sqrt Z .
\]
The four real characters are the conjugates of a single character.
Their matrix has determinant $\pm\sqrt Z$ by orthogonality.
Galois acts on its rows by the regular permutation action.
In the biquadratic case this fixes the determinant and each pair
partition, so the $j_i$ are integers. In the cyclic case a generator
negates the determinant and interchanges two of the partitions.
Writing $\sqrt Z=w\sqrt f$ with $f$ squarefree, the three values are
\[
 i\sqrt f,\qquad (l\sqrt f+h)/2,\qquad (l\sqrt f-h)/2
\]
with integral $i,l,h$ and $h>0$. Indeed the first value and the
sum of the other two change sign, while their difference is fixed.
For the invariant partition the difference of its two products
divided by $\sqrt Z$ is fixed as well. Its square is $fi^2-4$.
Equal codegrees would force two pairs of equal entries or four
equal entries by transitivity, making $\sqrt Z$ rational, which
excludes this in the cyclic case. For distinct entries equality
of two pair sums is impossible by factoring their difference.

For the signed search $S\le84000$. Thus the middle identity bounds
all three $j_i$. In the biquadratic case enumerate them in increasing
order, allowing equality. In the cyclic case enumerate
$F=\sqrt{fi^2-4}$ using $16(F^2+4)\le(S-8)^2$, then $l,h$ using
$fil+8\le S$ and $h+4\le l\sqrt f$. The last identity determines
$\sqrt Z$ by a quadratic equation. Its discriminant is
$\prod(j_i^2-4)$. Put $E=vwf$, so $b_s=1-2v/w\ge1/4$ and
$8v\le3w$.

For an ordinary quartic orbit the field is the same. Its product
of codegrees divides the signed product by $d\mid D$ and taking
norms. Hence its $w$ divides the signed $w$. Using unadorned
letters for the ordinary parameters, enumerate $v$ with
$8v\le3w$ and $i$ for one partition, taking the smallest
$j_i=i$ if $f=1$. Elimination of the other two values gives
\[
 (2S-wfi)^2=wf(fi^2-4)\bigl(w-4(v-i)\bigr).
\]
The other two have sum $(v-i)\sqrt f$ and product
$S-4-fi(v-i)$. This specifies a finite list.

Here are the field tests for the biquadratic list. For a simple
orbit each nonzero difference
$(D_aD_b-D_cD_d)/\sqrt Z$ spans the nontrivial character line
corresponding to its partition. Thus the nonunit square classes
of $j_i^2-4$ belong to distinct quadratic subfields. At most one
difference vanishes. Any two of the subfields recover the third
by multiplying square classes. The product of the three fundamental
discriminants is the discriminant of $K$ by the conductor--discriminant
formula. It divides the ordinary $Z$, the discriminant of the
order obtained by evaluating the integral basis of the ring at
its dimension character. The signed and ordinary fields must agree.
For a repeated signed orbit the parameters have the form $2,2,c$.
When $c>2$ the squarefree part of $c^2-4$ must divide the field
discriminant. As a further check the signed polynomial must be
a power of a single irreducible polynomial. This follows directly
from transitivity on the four character slots.

In degree three write the product of the three signed conjugates
as $n^3 e$ with $e$ cube-free. Their polynomial is
\[
 X^3-nvX^2+n^2ekX-n^3e,\qquad k=n-n/A .
\]
Indeed $A\mid D$ implies $A\mid n$ by taking norms, and the
$d$-number property gives $\operatorname{rad}(e)\mid v$.
Every prime in $e$ ramifies in this cyclic cubic field, hence is
$3$ or $1$ modulo three. Since the reciprocal sum of the triple
is at least $1/2$, its smallest member is at most six. This bounds
the trace and norm by $2D+6$ and $6D^2$. Newton's inequalities
give $3ek\le v^2$ and $3v\le ek^2$. Use these same inequalities
for ordinary triples whose norm divides the signed norm and test
irreducibility and the square discriminant.

For a quadratic pair write its norm as $n^2 f$ with $f$ squarefree.
The trace is a multiple of $nf$ by the $d$-number property. The
reciprocal sum fixes the sum of reciprocals of the complementary
pair. In degree two the product of each pair divides the signed
norm, by divisibility of each codegree into $D$ and taking norms.
For two rational members this follows since each divides $n$.
When $[K:\Q]=4$ but $d$ is quadratic, the square of the product
of either ordinary pair divides the quartic signed norm. Its
product therefore divides the signed $w$. In each case test the
field inclusions, the inequalities of Lemma~\ref{mom} and the
congruences modulo four above.

\smallskip
\noindent\emph{Reconstruction.}
A simple spectrum forces self-duality, since a nonreal character
would have the same codegree as its complex conjugate. The
characters separate the basis elements and send duals to complex
conjugates.
Each spectral projection of $e_0$ has squared length $1/f$
by character orthogonality. Thus $e_0$ is cyclic for $\Omega$.
The moments $(\Omega^j)_{00}=\sum f^{j-1}$ determine the Gram matrix
of $e_0,T,W,\Omega W$ with $T=\Omega e_0$ and $W=\Omega^2e_0-ST$.
Enumerate the last three coordinates of $T$ by their length, then
those of $W$ by their length and inner product with $T$. There are
at most two final choices for $\Omega W$. Symmetry and the trace give
$\Omega$ on the orthogonal complement of
$\operatorname{span}\{e_0,T,W\}$. Each multiplication matrix is now determined
by commutation with $\Omega$ and its value on $e_0$.

For the bounds use $u$ equal to the floor of the largest signed
quadratic root or to the floor of the quotient of the second power
sum by the first in the higher degrees. In the latter case all
four slots belong to the orbit in degree four and we use only
the triple in degree three. One may raise $u$ to four since $D\ge4$.
In \eqref{mom2} replace the radical in the upper bound on $b$ by
$\lceil 10^4\sqrt{3(u-1)}\rceil/(10^4(u-1))$ and $D$ by $u$.
These replacements increase the bound. Use the corresponding
upper bound on $b_s$ from \eqref{mom1}.

For distinct dimension orbits the simple-spectrum reconstruction
in \texttt{four.js} gives the following counts. A labelled tensor
is counted with its spectrum pair.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Ordinary orbit & Spectrum pairs & Ordinary tensors & Signed matches\\
\midrule
Quartic & 5 & 11 & 0\\
Cubic & 8 & 0 & 0\\
Quadratic & 25 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}
For each ordinary tensor enumerate signed coefficients between
the two opposite bounds in steps of two. Test the sum of squares,
associativity and the signed Casimir polynomial. For the seven
remaining quadratic spectra with a repeated root use the ten
symmetric nonunit triple coefficients $[X_iX_jX_k:1]$. The sum
of their squares with ordered multiplicities is $S-10$, since
the triples meeting the unit contribute ten. Test the identity
duality and a transposition, identifying dual triples in each case.
The rings left by this last test are FF and $\mathrm Q2e$ for
$e=0,1$. FF has a pivotal realization. For either $\mathrm Q2e$,
choose the sign of the lift of $g$ to make its dimension one and
choose the lift of $Y$ by multiplying that of $X$ by this lift.
The signed dimension $z$ of $X$ then satisfies
$z^2=1+jz$ with $j=0,\pm2,\pm4$. Since $D=2+2z^2$ has quadratic norm $16+4j^2$
and the norm of $d$ is 80, divisibility implies $|j|=4$. In particular a Galois
conjugate is pseudounitary. In the cases of equal dimension orbits
choose the conjugate with $D=d$. This gives pseudounitarity by
definition. We can therefore apply the pivotal classification
\cite[Theorem 1.1 and Table 1]{DPP}. Removing the two pointed rings, the order-three
Tambara--Yamagami ring, and the representation rings of $A_4$ and
the dihedral group of order ten gives the ten rings in Table~\ref{tab}.

\end{proof}

\subsection{The equal-rank computation}
The sign automorphism exchanges pairs of scalar blocks or acts inside
a matrix block. Since the fixed algebra is commutative, a fixed
matrix block has size at most two. In a fixed block of size two the
two eigenspaces of an implementing involution have dimension one.
A fixed scalar block would make the even dimension strictly larger.
Thus the odd left module contains every even character once.
Consequently
\[
 \tr L_i=\tr N_i,\quad L_{i^*}=L_i^t,\quad
 \sum_{a,b}(L_i)_{ab}^2=\tr(N_iN_{i^*}),
\]
where $N_i$ is the regular neutral multiplication matrix.
For self-dual generators these give a finite list of symmetric
nonnegative integer matrices. In $\mathrm Nc$, $g$ has cycle type
$(3,1)$ and
\begin{equation}\label{near}
 L_X=\begin{pmatrix}aJ_3&b\one\\ b\one^t&c-3a\end{pmatrix},
 \qquad b^2=1+a(c-3a).
\end{equation}
Here $J_3$ is the all-ones matrix and $\one$ in the off-diagonal
block is the column of three ones. In Q11 the matrix of $g$ is a pair
of transpositions. On the negative eigenspace $L_X$ is integral
skew-symmetric with square $-I$. On the positive eigenspace it is
symmetric with diagonal $a,2-a$ and off-diagonal $b$ satisfying
$b^2=1+a(2-a)$, so $a=0,2$.

\begin{lemma}\label{cl:equal}
For the ten neutral rings in table order the counts of associative
extensions, prior to categorical exclusions, are
$2,2,1,4,6,4,4,8,2,1$.
\end{lemma}
\begin{proof}[Computer-assisted proof]
For FZ, FF and E use the first two generators and their product.
For A start with $Z=X_3$, so $X_1=Z^2-1$ and $X_2=X_1Z-Z$.
For H start with $X=X_1$, so $X_3=X^2-1$ and
$X_2=XX_3-X-X_3$. For the Q rings try the fixed-point-free
involution for $g$ and the matrices for $X$ above. In all cases
retain only matrices satisfying every neutral product.
For each action try the ten involutions $p$ on four letters, use
\eqref{rec}, and test duality and all $8^4$ associativity coefficients.
Take orbits under the neutral automorphism group and the permutations
of the odd basis.

As a second enumeration, \texttt{review.py} uses just the ten
neutral tensors as input to the search. For each undetermined
generator it assigns nonnegative integers to matrix entries
with the prescribed trace and sum of squares. Transposition,
permutations from invertibles and any product equation with
only one unknown matrix determine further entries. It retains
every solution of the joint equations and tests the full products
for every odd duality. The respective numbers of labelled actions
are $12,24,24,16,24,12,12,24,48,24$. Both enumerations give the
same counts of graded isomorphism classes.
\end{proof}

We next exclude two N3 classes and six Q20 classes and construct the
remaining extensions.

\section{The two near-group cases}
We use the identification
$\BrPic(\B)\simeq\Aut^{\mathrm{br}}(\Zc(\B))$ and the extension
theory of \cite{ENOH}. When the invertible group of the center is
$C_3$, any element of order dividing two gives a cyclic extension
since $H^3(C_2,C_3)=H^4(C_2,\CC^\times)=0$ for either action.

Suppose the invertible objects of the center project isomorphically
onto $\langle g\rangle$ and form a nondegenerate factor $P$.
Write $\Zc(\B)=P\boxtimes D_0$. The involution $J$ inverting $P$
and fixing $D_0$ is central. It gives the endpoint $a=c/3$ of
\eqref{near}. To see this, choose a Tambara--Yamagami category
$\mathcal T$ on $C_3$ whose central pointed factor has the inverse
metric, using \cite{GNN}. Take modules in $\B\boxtimes\mathcal T$
over the regular algebra of the diagonal central Tannakian subgroup.
On the neutral part free induction from $\B\boxtimes1$ gives an
equivalence, by full faithfulness and dimension. In the odd part
the three $g^j\boxtimes m$ form a free orbit and $X\boxtimes m$
splits into three simples. Here $m$ is the noninvertible simple of
$\mathcal T$. The orbit object has internal end $\sum g^j$.
The central objects from $D_0$ descend with their half-braidings.
Indeed the objects of $D_0$ centralize the diagonal algebra, so
their left and right central actions on the odd component agree.
The bimodule is nonregular since the simple fixed by $g$ has
internal end $\sum g^j$ rather than $X^2$. Its associated braided
autoequivalence fixes $D_0$ and is nonidentity. It must act on $P$
by inversion, the only nonidentity isometry. Thus the left action
of $g$ is the right action of $g^{-1}$. Conversely the algebra
on $\sum g^j$ is unique up to isomorphism by $H^2(C_3,\CC^\times)=0$.
The regular and opposite endpoint left modules therefore correspond
to $\Out(\B)$ and $J\Out(\B)$ respectively.

For N3 write $x=(3+\sqrt{21})/2$. On sphericalizing,
$z^2=3+jz$ with $|j|=1,3$. The norm of $6+jz$ is $36+3j^2$,
so divisibility by $d=6+3x$ forces $|j|=3$. Work in a pseudounitary
conjugate. The rows of $I(1)$ after forgetting are
$1,1+X,1+g+X,1+g^2+X$. The three new rows of $I(g)$ have the form
$g+g^2+aX,g+bX,g+cX$ with $a+b+c=2$, using the induction Gram
matrix. If $b,c>0$, a central simple would have dimension two,
impossible since $d$ has odd norm. Thus $g$ lifts to the center.
The lift is unique since $\B=\B_{\mathrm{ad}}$. Degeneracy of the
pointed part would make it Tannakian. De-equivariantizing would give
three summands of dimension $x/3$, which is not an algebraic integer.

An involution in $\Out(\B)$ inverting $g$ would give an action, since
inner equivalences are trivial and the identity functor has no
nontrivial tensor automorphism. Its equivariantization has sign $u$,
an orbit object $P_0$ of dimension two and lifts $R,uR$ of $X$, with
\[
 P_0^2=1+u+P_0,\quad P_0R=R+uR,\quad
 R^2=u^e+P_0+mR+(3-m)uR.
\]
If $e=1$, duality gives $2m=3$. For $e=0$ evaluate at
$u=-1,P_0=0,R=t$. The codegree $2+2t^2$, with
$t^2=1+(2m-3)t$, lies in a quadratic field of discriminant 5 or 13
and is irrational. Center induction puts it in $\Q(\sqrt{21})$,
a contradiction. This excludes the noncommutative regular case.
An involution giving the commutative opposite endpoint would, on
multiplication by $J$, give the same forbidden outer involution.

For N6 choose the model of \cite[Theorem 5.2]{EM}. Its center
decomposes as $P\boxtimes D_0$, with $D_0$ the local module category
at $\mathrm{SU}(3)_9$ and braided symmetry group $S_4$.
Thus $\BrPic(\B)=C_2\times S_4$. Each sign on $P$ has ten elements
whose square is one. Their extensions have odd rank at most four.
Indeed the sign automorphism of the extension has nonnegative
trace on its complexified algebra, by the block argument above.
The two characters with $g=1$ each occur once on the odd component.
The Perron character has multiplicity one by indecomposability,
and its conjugate has the same multiplicity. The two nontrivial
$C_3$-characters occur together since the matrices are real.
The only possible ranks are therefore two and four. Rank two would give
an integer square $3+a(6-a)$ for $0\le a\le6$, which is impossible.
By \cite[Example 13.10]{Iz} the outer group is dihedral of order eight
and has an involution inverting $g$, obtained by multiplying the two
displayed generators there. See also \cite{Re} for unitary representatives.
The identity and this involution give both signs at the regular
endpoint. Their products with the central involution $J$ give
both signs at the opposite endpoint. The map on the outer group
to the isometries of $P$ is onto, so each endpoint coset contains
four elements of either sign. Together their cosets account for
at most eight elements of either sign. The remaining
elements realize the middle action $a=1$ with both signs.

\section{The quadratic rings}\label{sec:q20}
The two models Q10 and Q11 are the de-equivariantizations in
\cite[Examples 12.11 and 12.12]{Iz}, see also \cite{EIP}.
The dual action exchanges $X,Y$ since the initial near-group
category has only one noninvertible simple. The original invertibles
have central lifts by \cite[Theorem 13.4]{Iz}. Their monodromy with
the subgroup of order two is trivial, as it is the square of the
symmetric bicharacter on that subgroup against the given element.
This gives the unique lift of $g$ in the quotient.
The crossed products for the trivial and exchange actions have an
odd invertible $t$ with $t^2=1$. Changing the product by the
nonidentity class in $H^2(C_2,\Inv\Zc(\B))$ gives $t^2=g$.
The fourth obstruction group vanishes. These are all four choices
in each row.

\subsection{The indicators for Q20}
Put $x=2+\sqrt5$ and $d=4+8x$. As above we can assume
pseudounitarity after Galois conjugacy. The four summands of $I(1)$
have dimensions $1,x^2,d/4,d/4$. Their total multiplicities of $X,Y$
are $0,4,2,2$. In $I(X)\oplus I(Y)$ let $W=2dx$ be the total
dimension and $P$ the part at twist one. Then
\[
 P\ge 4x^2+d=8+24x,\qquad
 P^2\le(W-P)((W+d(\nu_X+\nu_Y))/2-P).
\]
If $\nu_X+\nu_Y\le0$ then $P\le W/3$, a contradiction. Thus both
indicators are positive and $P\le2dx(x+1)/(3x+1)$.
The four rows of $I(g)$ forget to $g+aX+bY$. Their twists have
square $\nu_g$. If $\nu_g=1$ then the positive part has dimension
$d/2=2+4x$ and gives at least $4+8x$ more to $P$, which violates
the upper bound. Thus $\nu_g=-1$.
There is no central lift of $g$. Otherwise $I(g)$ translates $I(1)$.
The two groups of rows each use 24 out of the squared norm 72 of
$I(X)+I(Y)$, and the second group has imaginary twists. The
remaining real contribution of absolute value at most $24x$
cannot cancel $8+24x$. Hence $\Inv\Zc(\B)=1$.

\subsection{Relative centers}
In the relative center for $\langle g\rangle$ neither $X$ nor $Y$
has a self-dual lift. Indeed either lift $z$ of $g$ from the center
of the pointed subcategory is central and self-dual. In the
normalized model the associator on $(g,g,g)$ is $-1$ and the
half-braiding on $g$ squares to $-1$, giving $z^2=1$.
Its indicator is $-1$. A self-dual lift $R$ of one noninvertible
would make $zR$ a self-dual lift of the other with opposite indicator.
For the sign rule let $\mathcal R$ be this relative center.
The central functor from $\Zc(\langle g\rangle)$ to $\mathcal R$
gives a tensor functor
$\Zc(\langle g\rangle)\boxtimes\mathcal R\to\mathcal R$
by multiplication. It preserves the positive pivotal structures.
A self-duality map on $z\boxtimes R$ goes to a self-duality map
on the simple $zR$, with the same transposition sign. In the
Deligne product that sign is the product of the two indicators.
Forgetting to the original category also preserves the sign on
these simple images. This contradicts $\nu_X=\nu_Y=1$.

In every nonregular Q20 table $gM=Mg$ and $MM^*=1+Y$ for the first
odd object $M$. Such an $M$ lifts, since $H^2(C_2,\CC^\times)=0$.
The product of the lift with its dual contains just the unit and
a self-dual lift of $Y$. This excludes all four nonregular tables.

Suppose next that $t^2=g$ and $tX=Xt$. Take the relative center
for $\langle t\rangle$ with underlying objects in $\B$.
Its eight invertibles are generated by the character $u$ of order
four and a lift $z$ of $g$. They are central. The eight other
simples form their free orbit on a lift $R$ of $X$. Write
$z^2=u^b$, $R^*=u^aR$. Restriction to $\langle g\rangle$ shows
that $b$ is even and $a$ is odd. In fact $u$ restricts to the
nontrivial character of $\langle g\rangle$, the restricted lift of
$g$ has square one, and the two restricted lifts of $X$ are dual
to one another. Choose an even representative of $b$ and replace
$z$ by $u^{-b/2}z$. This leaves $R^*=u^aR$ unchanged and gives
$z^2=1$. The new $z$ still maps to $g$ and lies outside $\langle u\rangle$.
In this normalization write
\[
 R^2=u^{-a}+LR,\qquad L=u^i+u^j+z(u^k+u^l).
\]
Duality gives $L^*=u^a L$. The permutation $s\mapsto-a-s$
on exponents modulo four has no fixed point. Thus
$i+j\equiv k+l\equiv-a\pmod4$.
Put $\iota=\sqrt{-1}$ and choose $\delta$ of modulus one with
$\delta^2=\iota^{-a}$. For $\chi(u)=\iota$ each of
$\iota^i+\iota^j$ and $\iota^k+\iota^l$ belongs to
$\{\sqrt2\,\delta,-\sqrt2\,\delta\}$. Since $z^2=1$, we can choose
$\chi(z)=\pm1$ to make $\chi(L)=2\sqrt2\,\delta$ after changing
the sign of $\delta$ if necessary. The algebra is free on $1,R$
over the group algebra. Its two extensions of $\chi$ have
$\chi(R)=\delta s$ with $s^2=1+2\sqrt2\,s$. Their formal codegrees
are $8(1+s^2)=8(6\pm2\sqrt6)$. All simple dimensions in this
relative center are $1$ or $x$, so induction puts these codegrees
in $\Q(\sqrt5)$, a contradiction.

\subsection{\texorpdfstring{Excluding an involution exchanging $X$ and $Y$}{Excluding an involution exchanging X and Y}}
Suppose $t^2=1$ and $tXt^{-1}=Y$. Conjugation by $t$ defines
a $C_2$-action on $\B$. Choose an isomorphism $t^2\to1$.
The scalar comparing its two composites on $t^3$ cancels against
its inverse on the dual factor of the conjugation functor.
Equivariantization by this action
gives a near-group category with a single noninvertible simple $\rho$
of dimension $r=4+2\sqrt5$ and $\rho^2=\sum h+8\rho$, the sum over
four invertibles. Its dimension is $\Delta=8+8r$. The indicator of
$\rho$ is positive by restriction to $X+Y$. The pointed associator
is trivial because $\rho$ is fixed. A Klein four group would contain
an involution projecting onto $g$, which is impossible. Thus the
group is cyclic with generator $h$, and $h^2$ has the central
bosonic lift $E$ from equivariantization.

Now $I,F$ refer to this near-group category. For invertibles $a,b$,
\[
 (I(a),I(b))=4\delta_{ab}+1,\quad
 (I(a),I(\rho))=8,\quad (I(\rho),I(\rho))=72.
\]
The four nonunit summands of $I(1)$ have images
$FR_0=1+2\rho$ and $FR_j=1+h^j+2\rho$ for $1\le j\le3$.
Multiplication by $E$ sends $I(1)$ to $I(h^2)$ and fixes $R_2$.
Besides $R_1,ER_3$ the object $I(h)$ has rows
\[
 FZ=h+h^3+k\rho,\quad FP=h+a\rho,\quad FQ=h+b\rho,
 \qquad k+a+b=4.
\]
The first two summands account for half the dimension and have
twists of square one. Since $h$ is not self-dual, the second moment
forces the other three twists to square to $-1$. The first moment
gives $\theta_{ER_3}=-1$ and $\theta_Z=-\theta_P=-\theta_Q$,
with $k=a+b=2$. Applying the same argument to $h^3$ shows that
the negative monodromy rows among those listed are exactly
$R_1,R_3,ER_1,ER_3$.

For the remaining rows with image $s\rho$ record the twist $s^2$
times, forming multisets $\Lambda_+$ and $\Lambda_-$ according to
monodromy with $E$. Orthogonality gives
\[
 |\Lambda_-|=\frac{\Delta^2/2-4(2+2r)^2}{r^2}=20,\qquad
 |\Lambda_+|=20-2(a^2+b^2)\le16.
\]
The negative pairs cancel in the first moment. Its real part gives
\[
 \Re\sum_{\Lambda_+}w=-(8+12r)/r=-4-4\sqrt5.
\]
Let $L$ denote the Galois average weighted by the quadratic
character modulo 5. Thus $L(\sqrt5)=\sqrt5$.
For a root of exact order $5m$, $(5,m)=1$, write its fifth-root
part as $\zeta_5^j$. By the quadratic Gauss sum,
\[
 L(w)=\left(\frac j5\right)\frac{\sqrt5}{4}
            \frac{\mu(m)}{\varphi(m)}.
\]
It vanishes for other orders. Hence equality forces sixteen terms
and $a=b=1$. Each term has order five or ten. Their ordinary
Galois mean has sum $-4$, so all have order five and
$L(w^2)=\sqrt5/4$. But the second moment of $I(\rho)$ gives
\[
 \sum_{\Lambda_+\sqcup\Lambda_-}w^2=
 \frac{\Delta-4(1+2r)-8(2+2r)+4(1+r)}r=4-2r.
\]
The negative sector must contribute $-8\sqrt5$ after applying $L$.
Its twenty terms can contribute at most $5\sqrt5$ in absolute value.
This proves the sixth exclusion.

\section{\texorpdfstring{Realizations from the two even parts of $2D2$}{Realizations from the two even parts of 2D2}}
Use the $\ZZ/4$ model in \cite[Section 3 and Theorem 4.1]{GIS},
with generator $\alpha$, $p=1$ and $z=0$. There are relations
\[
 \beta\alpha=\alpha\beta,\quad
 \beta\rho=\operatorname{Ad}(u)\alpha\rho\beta,\qquad
 \beta^2=\operatorname{Ad}(v)\alpha.
\]
The relation for $a(h+2g)$ at $g=2$ and
$\epsilon_2(h)=(-1)^h$ gives $\chi(2)=-1$. Also $\mu(2)=\chi(2)$,
so $\alpha^2(u)=-u$ and $\alpha^2(v)=-v$.
On the crossed product by $\alpha^2$, extend $\alpha,\rho,\beta$
by sending the implementing unitary $\lambda$ to $-\lambda,\lambda,
\lambda$, respectively. Checking the three relations on $\lambda$
uses exactly the two minus signs above. By \cite[Section 4]{Gr}
the first two extensions give the standard Q20 category $\mathcal Q_1$.
The third induces an autoequivalence exchanging $X,Y$ whose square
is inner by $g$. As the center has trivial invertible group
and $H^4(C_2,\CC^\times)=0$, the extension exists by \cite{ENOH}.
The odd bimodule is regular on the left, so it contains an
invertible $t$ inducing this autoequivalence, up to an inner
autoequivalence. Conjugation by $t$ fixes $g$. Changing $t$ to
$gt$ leaves the square unchanged. The kernel of
$\Inv(\B)\to\Aut_\otimes(\B)$ consists of objects having a central
lift, so the inner square forces $t^2=g$. This realizes the
regular noncommutative table.

Take a separable algebra on $1+X$ and transport the extension to
its dual $\mathcal Q_2$. The odd category consists of bimodules
between $1+X$ and its image $1+Y$. The Gram matrix of the four
free bimodules is
\[
 (I+N_X)(I+N_Y)=
 \begin{pmatrix}1&1&3&3\\1&1&3&3\\3&3&13&13\\3&3&13&13\end{pmatrix}.
\]
The first two free objects are isomorphic simples and the last
two have identical multiplicity vectors. Subtract three copies
of the first simple from either of the last two. The remaining
squared norm is four, hence the vector has one entry two or four
entries one. Every simple occurs in a free object by adjunction.
Thus the odd rank is two or five.

For clarity, the even-part data in \cite[Section 4]{Gr} give
dimensions $1,\phi,\phi,\phi^2,\phi^2,\phi^3$, where
$\phi=(1+\sqrt5)/2$, with the two objects of dimension $\phi^2$
dual to one another. Write $A,B$ for the objects of dimension
$\phi$. The complement of $1$ in $AA^*$ is a self-dual object of
dimension $\phi$. Duality thus fixes both $A$ and $B$. Now $AB$
has no unit summand, hence is simple of dimension $\phi^2$, and
$BA$ is its distinct dual. By reciprocity $[A^2:B]=[AB:A]=0$,
so $A^2=1+A$ and likewise $B^2=1+B$. The object $ABA$ contains
none of $1,A,B$, by pairing $AB$ with $A,A^2,BA$, respectively.
Its dimension forces it to be the remaining simple of dimension
$\phi^3$. The same applies to $BAB$. This proves \eqref{braid}.

On the odd component $L_A$ satisfies the irreducible quadratic
$T^2-T-1$, so its rational representation has even dimension.
The rank is consequently two. A nonnegative symmetric integral
matrix of size two satisfying the quadratic has diagonal entries
$0,1$ and both off-diagonal entries one. The common positive
dimension vector orders the diagonal entries in the same way
for $A$ and $B$. The two distinct dimensions also force both
odd simples to be self-dual. This gives exactly the action and
duality of the noncommutative ring in Lemma~\ref{six}.

\section{The remaining rank patterns}\label{other}
In a rank-two component the Fibonacci generator acts by its regular
matrix. Thus four components of rank two give exactly the FZ row.
For $(4,2,2)$ the dimension field has degree two. In either nontrivial
component the two dimensions are $m,m\lambda$, with $\lambda>1$.
Duality and the square of the smaller simple require
$m\in\ZZ_{\ge0}+\lambda\ZZ_{\ge0}$. The neutral rings A and E have
dimension characters of larger degree. In FZ one has $m=\sqrt2$
and $\lambda=(1+\sqrt5)/2$. In FF one has $m^2=1+\lambda^2$ of norm
five for the same $\lambda$. Neither works. Neither N3 nor N6 has
a two-point action since $3+a(c-a)$ cannot be a square.
In H the objects of dimensions $x$ and $x-1$, $x^2=1+3x$, force
the two diagonal entries for $x$ to be positive. The off-diagonal
entry would have square three. In Q10 and Q11 one has
$m=\sqrt2,\lambda=1+\sqrt2$. Finally $g$ in Q20 cannot fix a simple
since its pointed associator is nontrivial.

\subsection{\texorpdfstring{Type $(6,2)$}{Type (6,2)}}
The two odd dimensions are distinct. Equality would make every
neutral FP dimension a row sum of an integral action matrix, which
would make $d$ integral. Write $M_0,M_1$ in increasing dimension.
Both are self-dual.
The odd action has the form
\[
 L_i=m_i I+n_i\begin{pmatrix}0&u\\u&v\end{pmatrix},
 \qquad (u,v)=1,\quad u,v>0 .
\]
Indeed the two different conjugate characters use the entire odd
space and extend to the full ring with either sign. In particular the
odd objects are central in the based ring. Simultaneous diagonalization
and the common positive eigenvector give the displayed form. Set
$A=m\cdot m,B=m\cdot n,C=n\cdot n$. For the trace $H$ and norm $N$
of $d$ one obtains
\[
 A+vB=u^2C,\qquad H=(4u^2+v^2)C,\qquad
 N=(4u^2+v^2)(AC-B^2).
\]
The residual four-dimensional algebra is commutative or a single
matrix block. In the latter case count its codegree $F$ as four
Casimir roots $2F$. Writing $f_i$ for the four residual roots gives
\[
 H/N+\sum f_i^{-1}=1,\qquad
 b=(H/N)^2-2/N+2\sum f_i^{-2}.
\]
These equations apply to the signed algebra as well.

For the signed assertion, the spherical character on the
sphericalization descends to the signed ring. It and its conjugates
are active on the odd space because the lifted simple dimensions
are nonzero. Since $\Q(d)\subseteq K$, both fields are quadratic.
The two real characters diagonalize all the signed action matrices,
with the transpose corresponding to duality. These matrices are
symmetric. The traceless parts are proportional, so their off-diagonal
entries and diagonal differences are integral multiples of a common
primitive pair. Neither coordinate vanishes, since otherwise the
characters would be rational. Change the sign of the primitive pair
and the sign of one odd lift as needed to obtain positive $u,v$.
For each neutral dual pair choose the first nonzero entry in the
first row positive. These sign changes preserve the bounds on
absolute values and the parity conditions.

The odd Casimir $\sum_i L_iL_i^t$ has eigenvalues the two active
codegrees by character orthogonality. It and the neutral regular
Casimir are formed from stacks of action matrices by taking Gram
matrices. The ordinary and signed stacks agree entrywise modulo two. Every
coefficient of a Gram characteristic polynomial is, up to sign, a
sum of squared minors. Corresponding minors agree modulo two and
their squares modulo four. Cancel the common monic active factor
modulo four to obtain the congruence of the residual polynomials.

\begin{lemma}\label{six}
There are exactly two rings of type $(6,2)$ in this case.
Both have $u=v=1$. The commutative example
is $\Fib$ tensored with the Tambara--Yamagami ring of $C_3$.
For the noncommutative example the neutral basis is
$1,A,B,AB,BA,ABA$ with
\begin{equation}\label{braid}
 A^2=1+A,\quad B^2=1+B,\quad ABA=BAB.
\end{equation}
The vectors in the action formula are
$m=(1,0,0,1,1,1)$ and $n=(0,1,1,1,1,2)$.
\end{lemma}

Here are details of the finite test. Let $t$ be the signed analogue
of $H/N$ and put $y_i=1/f_{i,s}$. The variance around
$a=(1-t)/4$ is $(b_s-t^2+2/N_s)/2-4a^2$.
If $D>1000$ and $t<1/60$, or $D>50000$ and $t<1/20$,
the variance bound forces $1/y_i\le13$.
The quantity $t^2+2\sum y_i^2$ is at most $0.538$ and $0.5051$,
respectively, by \eqref{mom1}, \eqref{mom2} and $2/N_s\le 2t/D$.
Indeed, if any $y_i\le1/13$, Cauchy--Schwarz gives the lower bound
\[
 t^2+2\bigl(1/13^2+(1-t-1/13)^2/3\bigr).
\]
This is decreasing over the two intervals and exceeds the
respective upper bounds even at their right endpoints.
Pair the roots into integers or conjugate pairs. A
nonintegral pair has sum at most 26 and product at most 169 dividing
the square of its sum. This gives 121 possible pairs. No choice of
two pairs meets either set of constraints. Equation \eqref{finite} then gives
$D\le813000$, $H_s\le815000$, $N_s\le33000000$.
To see the cutoffs, for $D>50000$ use
\[
 D/40\le tD/2\le 1+5(12+2\sqrt{5D}).
\]
For $D\le1000$ use $N_s\le D^2$. For larger $D$ substitute
$t\ge1/60$ up to $50000$ and $t\ge1/20$ thereafter into
$N_s=D^2/(tD-1)$ and $H_s=D+N_s/D$.
Write $N_s=n^2f$ with $f$ squarefree. The trace is a multiple of
$nf$. The odd and neutral Casimir polynomials agree modulo four
with their signed counterparts. Enumerate the reciprocal sums using
integer divisors of $n$ and quadratic pair norms dividing $N_s$.

The search first sets $\delta=4u^2+v^2$. The action identities give
\[
 \delta\mid\gcd(H,N),\qquad H^2-4N=\delta(2B+vC)^2 .
\]
Each divisor gives $C=H/\delta$, at most two values of $B$ and
$A=u^2C-vB$. Use both signs in the signed calculation. For the
ordinary matrices enumerate the five remaining pairs $(m_i,n_i)$
in lexicographic order with their three prescribed inner products.
Entrywise bounds on the signed matrices imply bounds on the squared
lengths of the three lists of entries. Corresponding squared
lengths agree modulo four and cross products agree modulo two.

If $P$ projects onto the span of $m,n$, the entries of $P$ have
denominators dividing any common integral multiple of the residual
formal codegrees. This follows from the trace expressions for the
complementary central idempotents. The two coordinates of the action
of $X_iX_j$ determine the projection of its coefficient vector.
The remaining squared norm is at most
$\max f_k(1-P_{ii})(1-P_{jj})$ by blockwise multiplication in the
orthogonal complement. More explicitly, a block with formal codegree
$F$ carries the norm $\|A\|_{\rm HS}^2/F$ from the coefficient
of the unit. Apply $\|AB\|_{\rm HS}\le\|A\|_{\rm HS}\|B\|_{\rm HS}$
in each block and sum. In the noncommutative case the complex-linear
duality fixes the two real characters and on the matrix block is
transpose relative to a symmetric or alternating form. Its trace is
$2+2$ or $2-2$. Since the unit is fixed, there are exactly four
self-dual neutral objects. The search gives $2337$ ordinary spectrum
records, $534$ action records including repetitions and $45$
labelled associative tables. The divisor convention used here is
spelled out in the remark on finite counts below.
Indeed with $L=AC-B^2$, $R_i=L(1-P_{ii})$ and $F$ an integer
upper bound on the residual roots, a product vector $x$ and its
projection $p$ satisfy
\[
 \sum_k(Lx_k-Lp_k)^2\le FR_iR_j,\qquad
 L(Lx_k-Lp_k)^2\le FR_iR_jR_k .
\]
In the signed test, for each product vector enumerate the signed
coefficients in the allowed parity intervals, keeping those giving
the required product of signed actions. The sum of their squared
norms over all products must equal the signed Casimir trace. Taking
separate lower and upper bounds for each product can only enlarge
the set. This test leaves two possible exceptions to pseudounitarity up to conjugacy.
Both contain Q20 and have a simple object fixed by $g$.
Such an object defines a rank-one module for the pointed
subcategory on $g$, which would trivialize its associator.
This contradicts $\nu_g=-1$ proved in Section~\ref{sec:q20}.
In all other cases the ordinary and signed dimension orbits agree.
Choosing $D=d$ makes the full category pseudounitary, since its
global and FP dimensions are then both $2d$. We subtract the
outer products of the rows of
$I(1)$ from the induction Gram matrix and apply \eqref{cap}.
All row dimensions lie in $\ZZ[\alpha]$ for $\alpha^2=u^2+v\alpha$,
$\alpha>0$. After clearing positive denominators, each comparison
reduces to the sign of $a+b\alpha$. For opposing signs of $2a+bv$
and $b$, compare $(2a+bv)^2$ and $b^2(4u^2+v^2)$.
Outside the family with all residual roots six this leaves
the two rings in Lemma~\ref{six} and a commutative table $R_B$,
which we now exclude.

\subsection{\texorpdfstring{Exclusion of $R_B$}{Exclusion of RB}}

In the ordered basis $1,P,Q,R,S,T$ the following digits give the
six coefficients of each product. The label $R_B$ distinguishes
this auxiliary table from the rings on the final list.
\begin{center}\small
\begin{tabular}{@{}c*{5}{c}@{}}
\toprule
$R_B$&$P$&$Q$&$R$&$S$&$T$\\
\midrule
$P$&110000&000100&001100&000001&000011\\
$Q$&000100&101000&010100&000001&000011\\
$R$&001100&010100&111100&000011&000012\\
$S$&000001&000001&000011&100122&011124\\
$T$&000011&000011&000012&011124&111246\\
\bottomrule
\end{tabular}
\end{center}
Here $u=v=1$, $m=(1,0,0,1,1,3)$, $n=(0,1,1,1,3,4)$ and
$\varphi=(1+\sqrt5)/2$. The odd action has characters $q=m+\varphi n$
and $\lambda=m+(1-\varphi)n$. We work in a pseudounitary
conjugate. The orbit identities of Section~\ref{sec:paired} apply
over $\Q(\sqrt5)$. Indeed, their proof uses positivity, commutativity and
the two active characters. The action on the even center fixes
the unit and the label for $\lambda$. Equivalently the mixed
matrix on the even basis is $qq^t+\lambda\lambda^t$ and the
multisets of dimensions identify the additional fixed label.
Write $F$ here for the neutral forgetful functor.
Let $\mathcal D\subset\B$ have basis $1,P,Q,R$. In the notation of
Section~\ref{sec:paired} there is a pair $V,W=\sigma V$ with
\[
 F(V)=1+P+Q+2R,\qquad F(W)=T,
\]
and no other nonunit constituent over the unit has forgetful image
supported on $\mathcal D$. This test uses all the row choices,
not just the first. For clarity, the nontrivial fixed row and the
four ordered pairs of rows in the basis $1,P,Q,R,S,T$ are
\[
 111123,\qquad
 \begin{array}{cc}
 (111200,000001)&(101012,000112)\\
 (110012,000112)&(100121,000012)
 \end{array}.
\]
The two outputs of \texttt{choices} differ by a permutation of the
pairs. The assertions on $V,W$ and the other unit rows are checked
in \texttt{check\_extra.py}.

Let $\mathcal H$ be the full fusion subcategory of $\Z(\B)$ consisting
of objects whose forgetful image lies in $\mathcal D$.
The functor $\mathcal H\to\mathcal D$ is dominant by $F(V)$.
Its right adjoint at the unit is $1+V$. The dimension formula
for a dominant tensor functor gives
\[
 \FPdim(\mathcal H)=(1+\varphi^2)^2(1+\FPdim V)
                  =70+30\sqrt5=d .
\]
For this formula, apply the functor to the regular object. Dominance
makes the image proportional to the target regular object, with
factor the unit multiplicity, which is the dimension of the right
adjoint at the unit. Now $\sigma\mathcal H$ contains $W$, and $T^2$
contains all six simples. Thus $\sigma\mathcal H\to\B$ is dominant
and has equal source and target dimensions. It is an equivalence,
so $\B$ would admit a braiding.

The subcategory generated by $P$ would be nondegenerate. Its symmetric
center is either trivial or the entire rank-two category, and a
symmetric fusion category over $\CC$ has integral simple dimensions.
By \cite[Theorem~3.13]{DGNO}, $\B$ would be the product of this
rank-two category with its centralizer. Multiplication by $P$ has
the three two-element blocks $(1,P),(Q,R),(S,T)$ with the smaller
dimension first. Thus the centralizer would have basis $1,Q,S$.
But $S^2=1+R+2S+2T$, a contradiction.

\subsection{The exceptional family}
The twelve residual tables have three invertibles and three
noninvertibles of dimension $x$ in the neutral component,
$x^2=1+cx$ with $c\in\{3,6,9,12,15\}$. Set
$y=\sqrt{c^2+4}$ and $\Delta=6(1+x^2)$.
For a neutral row of the center write $s$ for the total multiplicity
of the three noninvertibles and $b$ for that of $g,g^2$. Write
$J$ for the distinct rows of $I(1)$. The Gram matrix gives
$\sum s^2=18c^2+36$ and $\sum sb=12c$.
The dimensions of the rows in $J$ are $1,1,x^2,x^2$ together with
either four rows of dimension $1+x^2$ or one of dimension
$2(1+x^2)$ with multiplicity two. Thus
\[
 \sum_J s^2=6c^2,\quad \sum_J sb=4c,\quad
 \sum_J s\dim Z=6cx^2+4c.
\]
The invertibles fix the odd simples and have trivial pointed
associator. Their third indicators force cubic twists in $I(g)$
and $I(g^2)$. The rows in $J$ use the entire twist-one share in
each induction. Record each twist outside $J$ with multiplicity
$s^2$ in $\Lambda$. Taking the first two moments of the induction
of the sum of the three noninvertibles gives
\[
 |\Lambda|=12c^2+36,\quad
 \sum_\Lambda\Re w=-6cx,\quad
 \sum_\Lambda\Re w^2=-6cx+6\nu y,
\]
where $\nu$ is the sum of their second indicators.
For the quadratic character of conductor $k$ cutting out $\Q(y)$,
the weighted Galois mean of a root of unity has size at most
$\sqrt k/\varphi(k)$. The first moment therefore requires at least
$1728,2592,10260$ terms for $c=9,12,15$, respectively, exceeding
the available totals. For $c=6$ the conductor is 40. At least 288
terms must have order of 2-adic valuation three and hence have zero
ordinary mean both before and after squaring. Each remaining term
contributes at least $-1$ to the sum of the two means. There are at
most 180 such terms, whereas the required sum is $-216$.

It remains to deal with $c=3$. Here the three inductions of the
noninvertibles coincide and $I(g)=I(g^2)$ has squared norm five.
One of the five rows in $J$ contains $g$. Outside $J$ there are
four additional rows containing $g$, two at each nontrivial cubic
twist. Indeed a single row with multiplicity two could not supply
both phases. At each phase the two values of $s$ sum to six, so
these four rows use at least 36 of the 144 squares outside $J$.
Every pure noninvertible row uses at least nine. Thus there are at
most 21 neutral central simples. By Verlinde the trace of the grading
sign equals the difference of even and odd central ranks. This
trace is nonnegative, and the odd simples come in pairs of opposite
twists. Hence there are at most ten pairs.

For each pair write the common image as $lM_0+jM_1$ and its twist
square as $w$. The odd dimensions are $\sqrt3,\sqrt3 x$.
The Gram matrix gives $\sum l^2=6,\sum lj=9,\sum j^2=33$.
Galois symmetry on normalized dimensions preserves $l$ and replaces
$j$ by $3l-j$ under conjugation of $x$ when $l>0$.
If $l=0$, then $j$ is fixed and $j\le2$ by integrality of
$2\sqrt{39}/j$.
A twist square of order divisible by 13 has at least six distinct
values in its Galois square orbit. If $l>0$, all six terms with
$l>0$ must occur in this orbit. Average
\[
 \sum (l^2+xlj)w=\nu_{M_0}\sqrt3(2+3x)
\]
over the 13-primary Galois factor. The means of $w$ and $\sqrt{13}w$
have absolute values at most $1/12$ and $13/12$. The left side has
mean of size at most $13/2$ and the right side $13\sqrt3/2$.
For $l=0$ a six-element orbit leaves room for at most four pairs
with $l>0$. Thus the nonzero $l$ are $2,1,1$. The corresponding
$j$ are $3$ and a pair summing to three. The pure rows must supply
15 or 19 squares, impossible with at most seven rows, six of them
having equal $j\in\{1,2\}$. All twist squares therefore have order
prime to 13. Comparing the coefficients of $x$ and of 1 in the two
second-indicator equations gives $\sum ljw=3\nu_{M_0}\sqrt3$
and $\sum ljw=2\nu_{M_1}\sqrt3$, the final contradiction.

\begin{proof}[Conclusion of Lemma~\ref{six}]
The signed and induction tests reduce the $45$ labelled products
to the two displayed rings, $R_B$ and the family with residual
roots six, up to relabelling. The last two exclusions complete
the reduction. The first ring is realized by the indicated tensor
product and the second by the bimodule construction above.
\end{proof}

\subsection{\texorpdfstring{Type $(5,3)$}{Type (5,3)}}
The neutral algebra has at least two different linear characters,
so in dimension five it is commutative. The same holds for the
signed algebra. Here the dimension field of the signed characters
contains $d$ because it contains the ordinary formal codegrees.
The ordinary FP character and its conjugates extend with both signs.
For the signed table use the spherical character and its conjugates,
since the signed dimension of each simple lift is nonzero. A fixed
two by two matrix block would require two more odd dimensions, while
only one is available. Thus both full algebras are commutative.
Call a neutral character active if it occurs in the odd action.
There are three active characters. In particular
$\Q(d)\subseteq K$ and $2\le[K:\Q]\le3$, so $K=\Q(d)$.
The conjugates of the dimension character account for at least
two active characters. If one further character occurs, it is
Galois invariant and hence integral. All active characters are
therefore real. Simultaneous unitary diagonalization now gives
$L_i^t=L_i=L_{i^*}$, and likewise in the signed calculation.

\begin{lemma}\label{five}
Every ring of type $(5,3)$ in this case has the following neutral
basis $1,P,U,V,W$ with $U^*=V$ and products
\begin{align*}
 P^2&=1+P+W,& PU&=V+W,& PV&=U+W,\\
 PW&=P+U+V+W,& U^2&=P+V,& V^2&=P+U,\\
 UV&=1+W,& UW&=P+U+W,& VW&=P+V+W,\\
 W^2&=1+P+U+V+2W.
\end{align*}
All three odd objects are self-dual. The odd action is
\[
 L_U=L_V=A=\begin{pmatrix}1&1&0\\1&1&1\\0&1&0\end{pmatrix},
 \qquad L_P=A^2-A,\qquad L_W=A^2-I .
\]
In particular $M_iM_j=\sum_X(L_X)_{ij}X$.
\end{lemma}

\subsubsection{Quadratic dimension field}
The third active character is integral. Denote its codegree by $k$
and the inactive codegrees by $a,b$. Put $L=a+b,M=ab$, and let
$H,N$ be the trace and norm of $d$. The reciprocal sum and the
ordinary mass $b_0$ in Lemma~\ref{mom} are
\[
 H/N+1/k+L/M=1,\qquad
 b_0=(H^2-2N)/N^2+1/k^2+2(L^2-2M)/M^2 .
\]
One may use the four residual numbers $2k,2k,a,b$ in the variance
argument for Lemma~\ref{six}. The same bounds apply to the signed
spectrum. Compare both the active and inactive characteristic
polynomials modulo four.

For the exceptional triple $(k,a,b)=(3,6,6)$ write the FP vector
$q=m+\lambda\beta$ with $m$ integral and $\beta$ primitive integral
and nonnegative. Let $\Pi$ be the orthogonal projection onto their
span. Since $6\Pi$ is integral, $h=\Pi e_0/(e_0^t\Pi e_0)$ satisfies
$\|h\|^2=3$ and $2h$ is integral. Writing $B=\|\beta\|^2$ gives
$\Pi=hh^t/3+\beta\beta^t/B$ and $B\mid12$.
Outside the unit, $2h$ has four coordinates of squared sum eight,
so $h$ has exactly two nonzero entries there, each $\pm1$.
The third active character also has two such entries. Orthogonality
forces their two supports outside the unit to meet once, and $\beta$
to have the same positive entry at all three positions. Its fourth
entry is also positive since $q$ has no zeros. Hence $B=4$ or $12$.
But $6\Pi-2hh^t$ is integral, forcing $B\mid6$.

In the other cases write $q=(r+\sqrt f\,s)/2$ for squarefree $f$.
FP dominance gives nonnegative integral $r,s$, and
\[
 r_0=2,\quad s_0=0,\quad
 r^tr=fs^ts=H,\qquad r^ts=\sqrt{(H^2-4N)/f}.
\]
Enumerate the integral third active character of squared norm $k$
orthogonal to $r,s$, normalized at the unit. Let $p$ be the projection
of $e_0$ onto the remaining plane, and $u$ a unit vector there
perpendicular to $p$. With $c=1/\|p\|^2$ the remaining real characters
are
\[
 cp+\sqrt{a-c}\,u,\qquad cp-\sqrt{b-c}\,u .
\]
Use both signs of $u$. For $a=b$ allow also a complex conjugate
pair with both radical terms multiplied by $\sqrt{-1}$.
Recover the products by character orthogonality. For the odd action
enumerate symmetric nonnegative integral matrices with prescribed
trace, squared norm and determinant for a separating basis element.
The three spectral projections then determine every other matrix.

The calculation yields eight marked tables with actions.
At $H=32,96,144$ the signed and ordinary dimension orbits agree,
so we take a pseudounitary conjugate. We treat $H=336$ directly
with signed dimensions.
\begin{enumerate}
\item At $H=32$ both neutral dimension lists are $1,1,1,1,x$,
$x=2+2\sqrt2$. There is a nonunit invertible $g$ with
$[FI(1):g]=1+3=4$ in the full category. The two rows each of
dimension $1$ and $1+x$ cannot contain $g$. The two rows of
dimension $d/4=2+x$ contain at most one copy each. The remaining
two have dimension $d/2$. Thus the twist-one contribution to $I(g)$
is at least $3d/2$, exceeding the bound $d$ in \eqref{cap}.
\item At $H=144$ the neutral dimensions are
$1,1,3+2\sqrt3,3+2\sqrt3,4+2\sqrt3$.
The required dimension $d/8=9+5\sqrt3$ in the neutral center
cannot be an integral combination of these numbers.
\item At $H=96$ put $z=2+2\sqrt2$ and use the order
$1,1,z,1+z,1+z$ for the dimensions. Write $g,X$ for the second
and third objects. The full induction Gram matrix on this list is
\[
 \begin{pmatrix}
 8&2&10&10&12\\2&8&10&12&10\\10&10&52&54&54\\
 10&12&54&72&66\\12&10&54&66&72
 \end{pmatrix}.
\]
The rows of $I(1)$ have dimensions $1,5+6z,4+4z$ twice each,
and $8+8z,4+4z$ once each. Paired rows have the same image by
the grading sign. Since $I(g)$ has positive twist-one contribution,
its second indicator is positive and all its twists are $\pm1$.
For a row write $b,x,y$ for the multiplicities of $g,X$ and
the sum of the last two multiplicities. In a row of dimension
$A+Bz$ in $I(1)$ these are $b,B-A+1+b,A-1-b$.
The two unit rows have $b=0$. The other four groups of rows have
dimensions $5+6z,4+4z,8+8z,4+4z$ with multiplicities $2,2,1,1$.
Their four $b$-values therefore satisfy $2b_1+2b_2+b_3+b_4=2$.
Subtract these rows in the Gram matrix. In the residual rows put
$v=y-2x$ and take dot products over the rows. The choice $b_3=2$
alone already contributes $56+60z$ to $I(X)$ at twist one,
exceeding \eqref{cap}. If $b_4=2$, then $v^tv=0$ and $b^tv=12$.
If $b_1=1$, then $x^tx=30$, $x^tv=14$, $v^tv=6$, again impossible.
In the two remaining cases the data are
\[
\begin{array}{c|ccc}
 &\text{gap for }g\text{ in units of }1+z&
 \text{contribution for }X&v^tv\\ \hline
 b_3=b_4=1&4&52+56z&42\\
 b_2=1&8&48+52z&18
\end{array}
\]
Restrict to the additional twist-one rows containing $g$.
If the first column of numbers is $r$, then
$\sum b(b+y)=\sum b(x+y)=r$ by irrationality.
Put $t=x-b$ and $s=\sum t^2$. Thus $\sum bt=0$ and either
$s=0$ or $s\ge2$. The extra contribution to $I(X)$ divided by
$1+z$ is
\[
 r+\frac{z}{1+z}s+\sum ty=r+2\sqrt2\,s+\sum tv .
\]
For $r=4$ and $s>0$ all $b$ equal one, $\sum y\le2$ and
$\sum ty\ge-2$. For $r=8$ and $s>0$ use
$2\sqrt2\,s-\sqrt{18s}\ge4\sqrt2-6$.
In both cases, including $s=0$, the total is at least $54+60z$.
This exceeds $2dz(z+1)/(3z+1)$ by $(6+14z)/(3z+1)$.

\item At $H=336$ all four cases require $D=24$.
Write the signed dimension vector as $R+S\sqrt3$ with positive
lifts. The integer vectors have squared lengths $12,4$ and are
orthogonal. Since $R_0=1,S_0=0$, the four absolute values of $R$
off the unit are $1,1,0,3$. Four nonzero entries of $S$ cannot
give zero dot product. Thus up to order the dimensions are
$1,1,1,2\sqrt3,3$. Denote the last two objects by $Y,Z$.
In the signed products the coefficient of $Y$ is necessarily
$R_i\delta_{jY}+R_j\delta_{iY}$. Comparing with the ordinary
coefficients in absolute value and parity gives no choice for the
first table, and forces $Y,Z$ to be the fourth and fifth objects
in the other three, in increasing FP dimension order.
The remaining signed spectra have third active codegree four and
inactive codegrees two and six. Hence all characters are real.
The third active character is $(1,1,1,0,-1)$ by orthogonality.
The two inactive characters vanish on $Z$ since $2(9/24)+1/4=1$.
The coefficient of $Z$ in the product of the two nonunit
dimension-one lifts is $2(3/24)-1/4=0$.
In one table these two objects are dual to one another. In the
other two the ordinary coefficient is odd. This excludes all four.
\end{enumerate}

\subsubsection{Cubic dimension field}
The three active characters are conjugate and the field is cyclic.
The two inactive codegrees $A,B$ are integers. Write the signed norm
as $n^3e$ with $e$ cube-free. Put $l=n-n/A-n/B$.
The signed polynomial is
\[
 X^3-nvX^2+n^2elX-n^3e .
\]
Here $A,B$ divide $n$ by divisibility in the field and
$\operatorname{rad}(e)$ divides $v$ by the $d$-number property.
The primes dividing $e$ ramify totally and are $3$ or $1$ modulo
three. If $D>2000$ then $A,B\ge3$. Indeed $A=2$ would imply
$b_s\ge1/2+2/B^2+(1/2-1/B)^2/3$, contrary to \eqref{mom1}
and \eqref{mom2}. Thus $\bar a\ge1/9$ and \eqref{finite} gives
$D\le34000$. The smallest conjugate is at most 18 even in the
case $A=2$, so the trace and norm are at most $2D+18,18D^2$.

Enumerate polynomials with square discriminant and compare the two
spectra by norm divisibility, congruences and the moment bounds.
The sum of the two inactive characters is integral of squared norm
$A+B$. Their difference, divided by $\sqrt{-1}$ if necessary, is
real and has integral outer product. It is therefore an integral
vector times the square root of a divisor of $A+B$. If $A\ne B$
both characters are integral. In the complementary three-space let
$p$ be the projection of $e_0$. The sum $w$ of the active characters
is integral, of squared norm $H$ and first entry three. Fixing one
varying coordinate on this circle leaves at most two possibilities.
Each active character has inner products $1$ and its codegree
with $p$ and $w$, respectively. Orthogonality and the lengths fix
the remaining components up to simultaneous reflection.

Three neutral tables remain. Two have $H=196$ and require signed
trace $84$. The action of the nontrivial invertible gives lift
dimensions $1,1,y,z,z$. Up to changing the sign of $z$ the products
give $y^2=2+2z$ and $yz=\varepsilon y+jz$, with
$\varepsilon=\pm1$ and $j=\pm2,\pm4$. A zero coefficient of $z$
in either equation cannot generate the cubic field. Thus
\[
 y^3-jy^2-(2+2\varepsilon)y+2j=0.
\]
Newton's identities give
$6+\tr(y^2)+2\tr(z^2)\in\{0,40,60,196\}$, which excludes $84$.
The case $H=42$ gives Lemma~\ref{five}.

\subsubsection{An integer reconstruction for both fields}
We give an independent test that avoids rounding in the reconstruction.
For inactive characters $\chi,\psi$ put $h=\chi+\psi$ and
$\chi-\psi=\sqrt t\,u$ with integral $h,u$ and nonzero signed
integer $t$. Indeed the pair is Galois invariant. The difference
changes by at most a sign and consists of algebraic integers, so
one can use a squarefree radicand. If $a,b$ are their codegrees,
$\|h\|^2=|t|\|u\|^2=a+b$,
$(a-b)^2=|t|(h^tu)^2$, and $h_0=2,u_0=0$. Negative $t$ is needed
only for a complex conjugate pair. Enumerate divisors of $a+b$.
The two rows on a product have entries
$(h_i h_j+t u_i u_j)/2$ and $(h_i u_j+u_i h_j)/2$.
In the quadratic case apply the same rule to $r,s,f$ and adjoin
the integral active row. Invert this five by five system over $\Q$.

In the cubic case let $\lambda$ run through the roots of
$X^3-HX^2+EX-N$ and let $q_\lambda$ be the associated character.
Use the three rows
\[
 w=\sum q_\lambda,\qquad U=\sum\lambda q_\lambda,\qquad
 V=2ab\sum q_\lambda/\lambda=2ab e_0-(a+b)h-(b-a)u.
\]
Here for unequal $a,b$ we take $t=1$ with the order of $u$
chosen accordingly. The rows are integral, and
\[
 w_0=3,\quad U_0=H,\quad w^tw=H,\quad
 w^tU=H^2-2E,\quad U^tU=H^3-3HE+3N.
\]
Both $w,U$ are orthogonal to $h,u$. Fixing one independent
coordinate of $w$ leaves a line and a sphere. The constraints on
$U$ give another line and sphere. Use integer discriminants for
both intersections. If $q_{\lambda,i}$ is expanded on
$1,\lambda,\lambda^2$, the three trace functionals given by $w,U,V$
determine its coefficients over $\Q$. Multiply modulo the cubic and
use the five rows to solve for each product over $\Q$.

For a separating generator $X_i$, the first three power sums of
its action are evaluations of the active trace row at $X_i,X_i^2,X_i^3$.
Newton's identities give its determinant. We test separation on
each reconstructed table by requiring the associated three
eigenvalues to be distinct. This also forces connected support.
Otherwise the strictly positive common dimension vector restricts
to the same eigenvalue on two nonempty blocks. Enumerate symmetric
nonnegative integer matrices with these invariants and connected
support. On the three active characters $1,X_i,X_i^2$ are a basis.
Use this basis to recover all the other action matrices by rational
linear algebra, then check every module product with integers.

\begin{remark}[Finite counts and choice of labels]
Throughout both quadratic searches, write a signed norm as $n^2 f$
with $f$ squarefree. A possible conjugate-pair norm $u^2y$ with
$y$ squarefree divides $n^2 f$ precisely when $u\mid n$ and
$y\mid\operatorname{rad}(fn/u)$. In particular a prime dividing
$n/u$ must be allowed even if it does not divide $f$.
For a signed quadratic take $u_0=\lfloor D\rfloor$. For a signed
cubic use $u_0=\max(5,\lfloor H-2E/H\rfloor)$ by the ratio of the
second to first power sums. In the upper bounds use
$\lceil\sqrt{4(u_0-1)}\rceil/(u_0-1)$ in place of
$\sqrt{4/(D-1)}$ and upper integer square roots elsewhere.
The quadratic calculation gives $519$ ordinary spectra, $22$ marked
neutral tables and eight with actions. A marking includes the
third active character. Identifying relabellings requires permuting
that character and all three tensor indices simultaneously. The
cubic calculation gives $23$ spectra, $32$ pairings and three tables.

For comparison, a separate search returned $29$ labelled quadratic
tables. Simultaneous relabelling gives $26$. Four of these, two
each at $(H,N,k,L,M)=(96,576,3,8,16)$ and $(160,640,4,8,16)$,
violate \eqref{mom2} with the stated outward bounds. The other
$22$ agree entry by entry up to marking-preserving isomorphism.
The three additional cubic spectra in that search have signed
$(H,E,N,A,B)$ equal to
\[
 (1710,11400,19000,5,5),\quad (1368,7296,9728,8,8),
 \quad (592,11840,18944,4,8).
\]
Their ramified primes include $19,19,37$, respectively.
They violate $(1-1/A-1/B)u_0\le3(13+4\sqrt{u_0})$ from
\eqref{finite} with $C=1$.
\end{remark}

\begin{proof}[Conclusion of Lemma~\ref{five}]
The quadratic calculation eliminates all eight marked tables
admitting odd actions. In the cubic calculation the preceding
exclusions leave the displayed products at $H=42$. The action and
duality determine every other product by \eqref{rec}.
\end{proof}

\subsection{Realization of the cubic table}
Let $\B$ be the adjoint subcategory of $\mathrm{SU}(3)_4$. In the
order of Lemma~\ref{five} the weights are
$(0,0),(2,2),(3,0),(0,3),(1,1)$.
The level-four fusion rule gives the displayed neutral products.
The pointed factor of $\mathrm{SU}(3)_4$ is nondegenerate, hence
so is $\B$, and $\Inv(\B)=1$. Apply the Dynkin diagram symmetry
on the first factor of $\Zc(\B)=\B\boxtimes\B^{\mathrm{rev}}$
and the identity on the second factor. The induced Brauer--Picard
element has order two. Both obstruction groups vanish by
$\Inv\Zc(\B)=1$ and $H^4(C_2,\CC^\times)=0$, so an extension
exists by \cite{ENOH}.

For a bimodule corresponding to a center symmetry $\alpha$, the
rank of the underlying left module category is
$\dim\operatorname{Hom}_{\Zc(\B)}(I(1),\alpha I(1))$.
Indeed by adjunction this counts the units in the underlying object
of the full center of the module category. That object is the sum
of the internal ends of its simple objects, each contributing one
unit. Here $I(1)=\bigoplus_T T\boxtimes T^*$ and the intersection
has exactly three summands, corresponding to $1,P,W$.
The active characters are the three conjugates of the FP character.
Thus $L_U=L_V$ is symmetric with trace two and squared norm six.
Irreducibility forces a path on three vertices. Two loops at opposite
ends would give a rational eigenvalue, so the action is precisely
the one in Lemma~\ref{five}. Its graph has no nontrivial symmetry.
Duality on the odd basis is consequently trivial, as the three
dimensions are distinct by the irreducible cubic polynomial.

\section{Completion of the non-weakly integral list}
For each of the ten neutral models use the product with
$\Vec_{C_2}$ for the direct product table. For FZ the other
construction is $\Fib\boxtimes\Vec_{C_4}$. For FF use the
semidirect product interchanging the two Fibonacci factors.
For A and H use the adjoint subcategory at level seven and the
rank-four Haagerup even part, respectively. The nonregular E
action is obtained from the category of all right modules over
the commutative separable algebra $0\oplus10\oplus18\oplus28$
in $\mathrm{SU}(2)_{28}$, using the labels for simple objects
as in \cite{KO}. Its action graph is $E_8$. The algebra is even,
so the two colors give a grading of ranks four and four. The
Perron vector has a unique minimum at the unit, ruling out the
regular extension. This gives E.1. The other constructions have
been given in the respective cases above.

\begin{proof}[Proof of Theorem~\ref{main}]
The equal-rank list yields $34-2-6=26$ tables. The four-component
case repeats the two FZ tables. The three-component case contributes
none. Lemmas~\ref{six} and~\ref{five} give two and one, respectively.
For each table the accompanying program reconstructs every product
using \eqref{rec}, checks duality, and checks all $4096$ coefficients
of associativity by integer arithmetic. It tests all $\binom{29}2=406$
pairs for based isomorphism. The unit is fixed, and the allowed
permutations of the remaining seven elements need not preserve the
grading. Invariants used for pruning are traces, squared norms and
multisets of coefficients of squares. No pair is isomorphic.
Direct comparison of the products in the two orders gives eighteen
commutative and eleven noncommutative tables.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:all}]
The three cases are exhaustive and disjoint since the
Frobenius--Perron dimension of each basis element is intrinsic.
Theorems~\ref{thm:main}, \ref{thm:int} and~\ref{main}
give $7+18+29=54$ rings. Every construction carries a faithful
grading, and the universal groups computed in
Appendix~\ref{app:catalog} all have a quotient of order two.
\end{proof}

\appendix
\section{The seven strictly weakly integral rings}\label{app:rules}
The following rules use the basis of simple classes. We give products
between basis elements, with $1$ as unit. A cyclic index is read modulo
the order of the corresponding cyclic group.

\subsection{\texorpdfstring{The rings $R_1,R_2,R_3$}{The rings R1, R2, R3}}
The basis consists of a group $G$ and $M_0,M_1$. Let $K$ be the unique
subgroup of order three and $\bar x$ the image of $x\in G$ in
$G/K=C_2$. For $(G,t)=(C_6,0),(C_6,1),(S_3,0)$, respectively, the
products are the group multiplication and
\[
 xM_i=M_i x=M_{i+\bar x},\qquad M_iM_j=\sum_{\bar x=i+j+t}x.
\]
The dual of $M_i$ is $M_{i+t}$.

\subsection{\texorpdfstring{The ring $R_4$}{The ring R4}}
The basis consists of $C_7$ and $N$. In addition to the group products,
$xN=Nx=N$ and $N^2=\sum_{x\in C_7}x$. The object $N$ is self-dual.

\subsection{\texorpdfstring{The rings $R_5,R_6$}{The rings R5, R6}}
The basis is $1,g,u,gu,P,uP,M_0,M_1$. Both rings are commutative.
The two parameters are $t=0,1$, respectively. Their relations are
\begin{align*}
 g^2&=u^2=1, & gP&=P, & P^2&=1+g+P,\\
 gM_i&=M_{i+1}, & uM_i&=M_i, & PM_i&=M_0+M_1.
\end{align*}
Moreover $M_iM_j=(1+u)g^{i+j+t}+P+uP$. All even objects are
self-dual, and $M_i^*=M_{i+t}$.

\subsection{\texorpdfstring{The ring $R_7$}{The ring R7}}
Use the basis $1,g,g^2,Z,Z^*,M_0,M_1,M_2$. The even ring is
commutative and
\[
 g^3=1,\qquad gZ=Z,\qquad Z^2=Z+2Z^*,\qquad
 ZZ^*=1+g+g^2+Z+Z^*,
\]
together with the dual relations. The three $M_i$ are self-dual and
\begin{align*}
 gM_i&=M_{i+1},& M_ig&=M_{i-1},\\
 ZM_i=M_i Z&=Z^*M_i=M_i Z^*=\sum_{k=0}^2M_k, &
 M_iM_j&=g^{i-j}+Z+Z^*.
\end{align*}

\section{The strictly weakly integral searches}\label{app:computation}
The accompanying file \texttt{verify\_rank8\_induction.py} uses
Python 3.9 or later with its standard library and assertions enabled.
No separate data files are required. The following commands run the
two versions of the computation.
\begin{verbatim}
python3 verify_rank8_induction.py
python3 verify_rank8_induction.py --audit
\end{verbatim}
The second command omits the early type bound from
Section~\ref{sec:search}, changes the order in which the equations
are solved, and checks the unit, dimensions and associativity again
on the completed tables. It increases the numbers of nonpointed
dimension lists from $40$ to $137$ at rank six and from $56$ to $342$
at rank seven. The counts from the tensor column of
Table~\ref{tab:search} onward are unchanged.

For $d=120$, \texttt{paired\_gram} counts partial arrays after
each pair. Starting with the empty array, these counts are
\[
 1,\quad31,\quad681,\quad5638,\quad1610,\quad27,\quad9.
\]
The function \texttt{obstruction210} verifies the residue calculation
in Proposition~\ref{prop:210}. For the rings in Appendix~\ref{app:rules},
\texttt{check\_examples} checks the unit, duality, reciprocity,
dimension identities and associativity. The realizations are proved
in Sections~\ref{sec:one}--\ref{sec:three}.

\section{Checking the complete list}\label{app:catalog}
In the companion archive run \texttt{bash run.sh} from its top-level
directory with Python 3.10 or later and Node.js 18 or later. Both
programming languages use only their standard libraries. Keep Python
assertions enabled. The file \texttt{rank8\_tables.json} contains
one record per ring. In each record the unit is indexed by zero
and \texttt{N[i][j][k]} is the multiplicity of $X_k$ in $X_iX_j$.
The fields \texttt{dual}, \texttt{degree} and
\texttt{universal\_product} record the involution, the degree
of each basis element and the product in the universal group.

The integral search is in \texttt{integral.py}. The program
\texttt{hopf16.py} also checks the symmetric pairing over
$\ZZ[\zeta_{16}]$ by reducing powers modulo
$\zeta_{16}^8=-1$ after clearing denominators. The computations
for nonintegral total dimension are distributed as follows.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
File & Computation\\
\midrule
\texttt{four.js} & Rank-four neutral spectra and tensors\\
\texttt{equal.js} & Equal ranks, reconstruction and isomorphisms\\
\texttt{review.py} & Second checks in neutral ranks four to six\\
\texttt{five.js} & Rank five, cubic reconstruction and \eqref{gauss}\\
\texttt{six.js} & Rank six, signed tests and central rows\\
\texttt{check\_extra.py} & Paired rows for $R_B$ and rank-five comparison\\
\bottomrule
\end{tabular}
\end{center}
For the rank-five cross-check let $w$ be the active trace row.
For every generator $X_i$ separately, enumerate all nonnegative
symmetric matrices of size three with power sums $w(X_i^j)$,
$1\le j\le3$. This time allow disconnected support. Combine
matrices using $\tr(L_iL_j)=w(X_iX_j)$, commutation and all
module equations. Modulo simultaneous permutation of the odd
indices, this recovers the action counts of all twenty-five
marked inputs. In rank six, \texttt{review.py} forms all eight
multiplication matrices for each of the forty-five intermediate
tables, checks duality and associativity, and compares the first
six power sums of the neutral Casimir with the three quadratic
factors. These power sums determine its characteristic polynomial.

For the combined verification \texttt{catalog.py} tests the unit,
nonnegative integral structure constants, both reciprocity identities,
duality and $8^4$ coefficients of associativity for each table.
A second program, \texttt{readback.py}, takes the final data as its
only input. There are $221184$ associativity coefficients and $1431$
pairs of tables. Basis permutations fix the unit. The programs use
invariants of individual basis elements to reduce the permutations.
No restriction on the degrees is used.

To compute the universal grading, start with the discrete partition
of the basis. Whenever two pairs of factors lie in the same respective
classes, identify all constituents of their products. Iterate until
no change occurs. The resulting product of classes is well defined
and associative. Duality gives inverses. Every group grading is
constant on the classes at each step, proving universality.
The following distribution is obtained directly from the tables.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Case & $C_2$ & $C_4$ & $C_2^2$ & Order eight\\
\midrule
Integral &13&0&0&5\\
Strictly weakly integral &4&1&2&0\\
Non-weakly integral &27&1&1&0\\
\midrule
Total &44&2&3&5\\
\bottomrule
\end{tabular}
\end{center}
The five cases of order eight are the pointed rings. In particular,
counting distinct grading choices would change the problem. These
tests concern multiplication tables. Existence of associators and
the exclusions of unrealizable candidates use the categorical
arguments in the text.

The integrality labels can be verified directly. In the first two
branches the file supplies $d_i^2$ for each simple. For every
nonzero $N_{ij}^k$ the number $d_i^2d_j^2d_k^2$ is an integer square.
Multiplying the dimension identity by $d_i d_j$ reduces it to an
integer calculation. For the last branch form the nonnegative matrix
$M$ of multiplication by $\Omega=\sum_i X_iX_i^*$. Its Perron root
is the total FP dimension. Starting at the all-ones vector, iterate
$v\mapsto Mv$ until $a v<Mv<(a+1)v$ entrywise for some integer
$a$. Each successful test gives a certificate of nonintegrality
by the Perron bounds. No floating point arithmetic is needed.

Finally, for each group table $U$ the program enumerates all
nonzero maps $b:U\to C_2$ satisfying $b(xy)=b(x)+b(y)$.
It counts a ring once for each different neutral rank that occurs.
The following counts need not be disjoint.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Case & $(4,4)$ & $(5,3)$ & $(6,2)$ & $(7,1)$\\
\midrule
Integral &11&2&4&1\\
Strictly weakly integral &2&1&5&1\\
Non-weakly integral &26&1&2&0\\
\midrule
Total &39&4&11&2\\
\bottomrule
\end{tabular}
\end{center}
The two overlaps are $R_1$ and $R_3$. Their universal grading
groups are $C_2^2$, and the four components have ranks $3,3,1,1$.
Depending on the subgroup of order two that is the kernel, the
coarsening has neutral rank four or six. This recovers
$39+4+11+2-2=54$ and explains the role of forgetting the grading.

\end{document}